\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[a4paper,textwidth=160mm,textheight=244mm,centering,headsep=7mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{bookmarksdepth=3,pdfauthor={Jiamin Li and Shuai Zhai},
  pdftitle={Waring--Goldbach for cubes and Prachar},
  pdfsubject={Two problems of Waring--Goldbach type},
  pdfkeywords={Waring--Goldbach problem, prime cubes, mixed powers of primes, cubic Weyl sums}}
\makeatletter
\@ifundefined{subjclassname@2020}{\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}}{}
\makeatother
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\F}{\mathbb F}
\newcommand{\cN}{\mathcal N}

\newcommand{\Maj}{\mathfrak M}
\newcommand{\Min}{\mathfrak m}
\newcommand{\Ser}{\mathfrak S}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\bt}{\boldsymbol t}

\newcommand{\starsum}[1]{\sideset{}{^*}\sum_{#1}}

\newcommand{\cR}{\mathcal R}
\newcommand{\PP}{\mathbb P}
\newcommand{\cW}{\mathcal W}
\newcommand{\bu}{\boldsymbol u}

\newcommand{\one}{\mathbf 1}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\wt}{\operatorname{wt}}
\newcommand{\en}{\operatorname{en}}
\newcommand{\ind}{\operatorname{ind}}

\newcommand{\ba}{\boldsymbol a}
\newcommand{\bk}{\boldsymbol k}
\newcommand{\cG}{\mathcal G}
\newcommand{\cE}{\mathcal E}
\newcommand{\av}{\mathbb E_Q\,}
\newcommand{\rmi}{\mathrm i}
\newcommand{\heading}[1]{\par\smallskip\noindent\emph{#1.}\enspace\ignorespaces}
\newcommand{\E}{\mathbb E}
\newcommand{\cA}{\mathcal A}
\newcommand{\by}{\boldsymbol y}
\newcommand{\bv}{\boldsymbol v}
\newcommand{\tr}{\operatorname{tr}}

\begin{document}
\title[Waring--Goldbach for cubes and Prachar]{Waring--Goldbach for cubes and Prachar}
\date{14 December 2026}

\author{Jiamin Li \& Shuai Zhai}

\address{Jiamin Li\\
Mathematical Research Center\\
Shandong University\\
Jinan, Shandong 250100\\
P. R. China}
\email{lijiamin@mail.sdu.edu.cn}

\address{Shuai Zhai\\
Mathematical Research Center\\
Shandong University\\
Jinan, Shandong 250100\\
P. R. China}
\email{zhai@sdu.edu.cn}

\begin{abstract}
In the Waring--Goldbach problem for cubes, we show that seven
prime cubes suffice in place of Hua's nine for every sufficiently
large odd integer not divisible by $9$. In Prachar's problem,
we omit the fifth power and prove that every sufficiently large
even integer $N$ has a representation $N=p_1+p_2^2+p_3^3+p_4^4$
in four prime variables. We obtain asymptotic formulae for both
representation counts, with or without the requirement that the
primes be pairwise distinct. By a direct congruence argument
we prove that the sixth moment of a cubic Weyl sum of length $P$
is $O_\eps(P^{3+\eps})$ for every $\eps>0$, uniformly for
coefficients of modulus at most one.
\end{abstract}
\maketitle
\markboth{Waring--Goldbach for cubes and Prachar}{Waring--Goldbach for cubes and Prachar}
\setlength{\abovedisplayskip}{6pt plus2pt minus2pt}
\setlength{\belowdisplayskip}{6pt plus2pt minus2pt}

\section{Introduction}\label{sec:intro}

In the Waring--Goldbach problem for cubes, Hua
\cite{HuaBook} proved that every
sufficiently large odd integer $N$ is a sum of nine cubes of primes.
When $9\nmid N$, seven prime cubes suffice. Very recently, Ding--Li--Liu--Sun--Zhao
\cite{DLLSZ} proved that every sufficiently large even integer is a sum of eight cubes of
distinct primes. In this paper, our first result shows that seven prime cubes
suffice for every sufficiently large odd integer $N$ with
$9\nmid N$, and gives a representation
\begin{equation}\label{cubes}
 N=p_1^3+\cdots+p_7^3
\end{equation}
with $p_1,\ldots,p_7$ distinct primes.

Our second result concerns Prachar's problem. In 1953, Prachar
\cite{Prachar} proved that every sufficiently large
odd integer can be written in the form $p_1+p_2^2+p_3^3+p_4^4+p_5^5$
with five prime variables. Omitting the fifth power leads to
the corresponding problem for even integers. Theorem \ref{thm:mixed}
shows that every sufficiently large even integer $N$ has a
representation in four prime variables
\begin{equation}\label{mixed}
 N=p_1+p_2^2+p_3^3+p_4^4
\end{equation}
with $p_1,\ldots,p_4$ again pairwise distinct.

Theorems \ref{thm:cubes} and \ref{thm:mixed} give asymptotic
formulae for the numbers of representations in \eqref{cubes}
and \eqref{mixed}, respectively, whether or not the primes are
required to be pairwise distinct. Both proofs rest on the same
sixth moment estimate for cubic Weyl sums, given in
Theorem \ref{thm:sixth} below.
Write $e(t)=\exp(2\pi\rmi t)$ and, for $P\ge2$, put
\[
 f_P(\alpha)=\sum_{1\le x\le P}e(\alpha x^3),\quad
 J_6(P)=\int_0^1|f_P(\alpha)|^6\dd\alpha .
\]
Hua's estimates \cite{HuaW} for the fourth and eighth moments
give $J_6(P)\ll_\eps P^{7/2+\eps}$ by Cauchy--Schwarz.
In 2021 Vaughan \cite[Theorem 1.2]{VauCubes} obtained
$J_6(P)\ll_\eps P^{7/2}(\log P)^{-5/2+\eps}$.
The cubic case of Hypothesis $K^*$, proposed by Erd\H os--Szemer\'edi \cite{ES} in 1973, predicts
$J_6(P)\ll_\eps P^{3+\eps}$. The exponent $3$ is best possible
since the diagonal terms alone contribute $\lfloor P\rfloor^3$.
We prove this case of Hypothesis $K^*$ in Theorem \ref{thm:sixth}.
For the two applications it suffices to improve on Hua's bound
where the cubic sum over primes is of intermediate size. In this
range any bound $J_6(P)\ll_\eps P^{\theta+\eps}$ with fixed
$\theta<25/8$ suffices. Theorem \ref{thm:sixth} gives the stronger
estimate $J_6(P)\ll_\eps P^{3+\eps}$, which supplies the required
saving in both applications.

Let $R_7(N)$ and $R(N)$ count the ordered representations in
\eqref{cubes} and \eqref{mixed}, respectively, with weight one.
A superscript $*$ restricts the count
to pairwise distinct primes. We use $\cR_7$ for either $R_7$ or
$R_7^*$ and $\cR$ for either $R$ or $R^*$.

The local conditions for solubility in units are $N\in\cN_7$ for
\eqref{cubes} and $2\mid N$ for \eqref{mixed}, where
\[
 \cN_7=\{N\in\N:2\nmid N,\ 9\nmid N\}.
\]
Indeed, the cubes of units modulo $9$ are $\pm1$, and the sums of
seven such signs run through exactly the nonzero residue classes
modulo $9$. Thus $3\mid N$ is allowed in Theorem \ref{thm:cubes},
whereas for $9\mid N$ every representation \eqref{cubes} must
involve the prime $3$. We verify sufficiency of the local conditions
in Sections \ref{sec:firstproof} and \ref{sec:secondproof}.

\heading{The Waring--Goldbach problem for cubes}
Write $E_7(X)=\#\{N\le X:N\in\cN_7,\ R_7(N)=0\}$.
Hua \cite{Hua} proved that $E_7(X)\ll_A X(\log X)^{-A}$ for
every $A>0$. Wooley \cite{W} obtained the power
saving $E_7(X)\ll_\eps X^{23/36+\eps}$. In bounds of the form
$E_7(X)\ll_\eps X^{\theta+\eps}$, Kumchev \cite{K05}, Kawada--Wooley \cite{KW} and Zhao \cite{Z} successively
reduced $\theta$ to $17/28$, $23/42$ and $1/2$.

\heading{Prachar's problem}
The first two summands in \eqref{mixed} already give rise to a
classical exceptional set problem. For even $n\not\equiv1\pmod3$
in $(X,X+H]$, Liu--Zhan \cite{LZ97} estimated the number of
exceptions to $n=p_1+p_2^2$ for $X^{7/16+\eps}\le H\le X$.
With all four bases prime,
Li--Liu--Zhang--Zhang \cite{LLZZ} proved that
\[
 \#\{N\le X:2\mid N,\ R(N)=0\}\ll_\eps X^{61/144+\eps}.
\]
Theorem \ref{thm:mixed} gives an asymptotic formula for each
sufficiently large even $N$.

For sums of unlike powers with unrestricted positive integer
bases, see Liu--Zhao \cite{LZ21}. For homogeneous systems in many variables, Br\"udern--Dietmann--Liu--Wooley \cite{BDLW}
treated forms of odd degrees with variables that are fixed integer
multiples of primes. Liu--Zhao \cite{LZ23} treated forms of a
common degree in prime variables, and Liu--Xie \cite{LX24,LX26}
considered systems of differing degrees. In \eqref{mixed} each
degree occurs just once. We exploit the relation between the two
even powers by estimating the corresponding sums jointly.

In both problems we count representations over the full ranges of
the primes. Since each representation has weight one, the prime
densities enter the singular integrals through the factors
$1/\log p_i$. We evaluate both integrals in Section \ref{sec:singint}.

\heading{Main results}
Write $L=\log N$. With a star denoting summation over reduced
residue classes, put
\begin{equation}\label{Cj}
 C_j(q,a)=\frac1{\varphi(q)}\starsum{x\bmod q}e(ax^j/q),\quad
 \Ser^{(7)}(N)=\sum_{q\ge1}\starsum{a\bmod q}C_3(q,a)^7e(-aN/q).
\end{equation}
For a prime $p$, put
\begin{equation}\label{sigma}
 \Ser_p(N)=\frac{p}{(p-1)^4}
 \#\bigg\{\bu\in(\F_p^\times)^4:\sum_{j=1}^4u_j^j=N
                \ \text{in }\F_p\bigg\},\quad
 \Ser(N)=\prod_p\Ser_p(N).
\end{equation}
We shall show that $\Ser^{(7)}(N)\asymp1$ for $N\in\cN_7$ and
$\Ser(N)\asymp1$ for even $N$. Put
\begin{equation}\label{bc}
 b=\frac{\Gamma(1/2)\Gamma(1/3)\Gamma(1/4)}{\Gamma(25/12)}.
\end{equation}

\begin{theorem}\label{thm:cubes}
Every sufficiently large odd integer $N$ with $9\nmid N$ is a sum
of seven cubes of distinct primes. As $N\to\infty$
in $\cN_7$, we have, for $\cR_7=R_7$ or $R_7^*$,
\begin{equation}\label{seven}
 \cR_7(N)=\frac{\Gamma(1/3)^7}{\Gamma(7/3)}
      \Ser^{(7)}(N)\frac{N^{4/3}}{L^7}
      \bigl(1+O(1/L)\bigr).
\end{equation}
\end{theorem}

\begin{theorem}\label{thm:mixed}
For every sufficiently large even integer $N$, equation \eqref{mixed}
has a solution in distinct primes. As $N\to\infty$
through even integers, we have, for $\cR=R$ or $R^*$,
\begin{equation}\label{eq:mix}
 \cR(N)=b\Ser(N)\frac{N^{13/12}}{L^4}
              \bigl(1+O(1/L)\bigr).
\end{equation}
\end{theorem}

For a proof of Theorem \ref{thm:mixed} by the projection method as well as 
algebraic theory of Gaussian integers, see also Li--Liu \cite{LL1234}. 

\heading{The cubic mean value}
For both of our problems the decisive estimate
is a sixth moment over the full unit interval, with a cubic phase
and arbitrary bounded coefficients.

\begin{theorem}\label{thm:sixth}
Let $P\ge2$ and let $a_x$ be complex numbers with $|a_x|\le1$.
For every $\eps>0$ we have
\begin{equation}\label{eq:sixth}
 \int_0^1\Big|\sum_{1\le x\le P}a_x e(\alpha x^3)\Big|^6\dd\alpha
 \le J_6(P)\ll_\eps P^{3+\eps}.
\end{equation}
\end{theorem}

We remark that, Davidson--Wooley \cite[Theorem 1.2]{DW} apply weak
Bombieri--Lang over $\Q$ to a family of hypersurfaces of general
type to obtain $J_6(P)\ll_d P^{3+2/d}$ for every integer $d\ge2$.
In the form stated in Proposition \ref{prop:obstruction}, this result
rules out certain systems of integral matrices satisfying both
local height bounds and interpolation conditions in Witt coordinates.
We know of no direct deduction of weak or strong Bombieri--Lang
from this finite obstruction result. Our proof uses neither form
of Bombieri--Lang nor the $abc$ conjecture itself.

To apply the obstruction, we impose a common linear
congruence modulo a prime $q\asymp B^{3+\eta}$ on $m$ primitive
solutions of \eqref{eq:equalcubes} of size $B$. The common
modulus and the $m$ cubic equations supply two coprime factors
which yield a net saving in height as soon as $(m-5)\eta>15$.
We show that for almost all choices of the coefficients the
congruence confines the solutions to a hypersurface of bounded
degree (Proposition \ref{classes}). Indeed, if this conclusion
fails, interpolation in Witt coordinates converts the two
divisibility estimates into a system of integral matrices and
polynomial identities forbidden by Proposition \ref{prop:obstruction}.
A second moment over the coefficients of the congruence then gives
$J_6(P)\ll_\eta P^{3+\eta}$ for every $\eta>0$.

By orthogonality, $J_6(P)$ counts the solutions of
\begin{equation}\label{eq:equalcubes}
 x_1^3+x_2^3+x_3^3=y_1^3+y_2^3+y_3^3,\quad
 1\le x_i,y_i\le P .
\end{equation}
Each solution contributes a term of modulus at most one to the
weighted integral. This gives the first inequality in
\eqref{eq:sixth} and allows us to restrict the sum to primes.

To relate \eqref{eq:equalcubes} to the mean square problem of
Erd\H os--Szemer\'edi \cite{ES}, let $r_3(n)$ count the ordered
representations of $n$ as a sum of three positive integral cubes.
Then
\[
 \sum_{n\le P^3}r_3(n)^2\le J_6(P)\le
 \sum_{n\le 3P^3}r_3(n)^2 .
\]
Thus the cubic form of Hypothesis $K^*$,
$\sum_{n\le X}r_3(n)^2\ll_\eps X^{1+\eps}$, is equivalent to
$J_6(P)\ll_\eps P^{3+\eps}$.
Hooley \cite{Hoo} and Heath-Brown \cite{HB} obtained the exponent
$3$ under hypotheses on the Hasse--Weil $L$-functions of cubic
threefolds. Under further hypotheses, including a ratios conjecture,
V. Y. Wang \cite[Theorem 1.7]{VW} obtained $J_6(P)\ll P^3$.

\heading{The minor arcs}
We now identify precisely which part of Theorem \ref{thm:sixth} is used in our argument. Write
$P=N^{1/3}$ and $F_j(\alpha)=\sum_{p^j<N}e(\alpha p^j)$. After
treating the arcs near rationals of small denominator, we are
left with a set $\cE$ on which Kumchev's estimate
\cite[Theorem 3]{K} gives $|F_3|\ll_\eps P^{13/14+\eps}$.
Using the bound $J_6(P)\ll_\eps P^{3+\eps}$ together with this
pointwise estimate gives $P^{55/14+\eps}$ for the seventh moment,
which is below the order $P^4(\log P)^{-7}$ of the main term.

We therefore split the range of $|F_3|$ at
\[
 H=P^{13/20},\quad T=P^{7/8+\kappa},\quad 0<\kappa<1/56.
\]
For $|F_3|\le H$, we use Hua's fourth moment estimate
\cite[Lemma 2.5]{Vau}. For $|F_3|>T$, we combine the truncated
restriction estimate of Henriot--Hughes \cite{HH} with
Kumchev's pointwise bound. Only the intermediate range
$H<|F_3|\le T$ requires Theorem \ref{thm:sixth}.
More generally, if $J_6(P)\ll_\eps P^{\theta+\eps}$, this range
contributes $O_\eps(T^{s-6}P^{\theta+\eps})$ to the
$s$th moment for $s=7,8$. To save a power of $P$ over $P^4$
and $P^5$, respectively, it therefore suffices that
\[
 \theta<4-\frac78=\frac{25}8\quad(s=7),\quad
 \theta<5-2\cdot\frac78=\frac{13}4\quad(s=8),
\]
provided that $\kappa$ and $\eps$ are sufficiently small.
Thus $\theta<25/8$ suffices for Theorem \ref{thm:cubes}, whereas
$\theta<13/4$ suffices for Theorem \ref{thm:mixed}.

The exponent $3$ in Theorem \ref{thm:sixth} leaves ample room in
both applications. In the mixed problem H\"older's inequality with exponents
$2,8/3,8$ separates $F_1$, $F_2F_4$ and $F_3$. Proposition \ref{prop:norm}
bounds the middle norm by $N^{3/8}L^C$. Since $P=N^{1/3}$, the eighth
moment estimate saves $1/168$ in the exponent of $N$ on $\cE$.

\heading{Outline of the proof}
Sections \ref{sec:grid} and \ref{sec:minor} treat the major and
minor arcs. Sections \ref{sec:firstproof} and \ref{sec:secondproof}
deduce Theorems \ref{thm:cubes} and \ref{thm:mixed}, respectively,
from Theorem \ref{thm:sixth}.

The proof of Theorem \ref{thm:sixth} begins in
Section \ref{sec:congruence}. We divide out the common divisor in
\eqref{eq:equalcubes} and group the primitive solutions by their
largest entry. For a largest entry in $(B/2,B]$, we impose a
linear congruence on the other five entries modulo a prime
$q\asymp B^{3+\eta}$, where $\eta>0$ is fixed.
Proposition \ref{classes} shows that for all but $O_\eta(q^3)$
choices of the four coefficients, a nonzero form of bounded degree
vanishes on all the resulting five-tuples. A second moment over
the coefficient vectors then bounds the number of primitive
solutions in this range by $O_\eta(q)$.

To prove Proposition \ref{classes} we argue by contradiction.
Section \ref{sec:input} produces a sequence of points satisfying
\eqref{relations}. In Sections \ref{sec:maps} and \ref{sec:jets}
we construct an auxiliary polynomial in Witt coordinates and
prove simultaneous divisibility estimates for its derivatives.
Section \ref{sec:finish} converts these estimates into the height
bounds \eqref{e:heights} and the interpolation conditions
\eqref{e:jets}, which Proposition \ref{prop:obstruction} shows
to be incompatible.

\heading{Notation}
In Sections \ref{sec:grid}--\ref{sec:secondproof} we write $p$ for
a prime, put $P=N^{1/3}$ and write $x\sim W$ for
$W<x\le2W$. We give $\T=\R/\Z$ Haar
measure of mass one and write $\|\alpha\|$ for the distance from
$\alpha$ to the nearest integer. The function $\tau$ counts positive
divisors. The constants $C$ and $\eps>0$ may vary from one occurrence
to the next, with $\eps$ arbitrarily small.

\section{The major arcs}\label{sec:grid}\label{sec:count}

We use a common finite grid to evaluate the major arc contributions
to the unweighted counts $R_7(N)$ and $R(N)$.

\subsection{Fourier inversion}
For a large positive integer $N$, put
\[
 P=N^{1/3},\quad L=\log N,\quad Q=8N+1,\quad
 \cG=Q^{-1}\Z/\Z,\quad \av f=Q^{-1}\sum_{\alpha\in\cG} f(\alpha).
\]
Write $\|f\|_{r,Q}=(\av |f|^r)^{1/r}$ and recall that
\begin{equation}\label{Fj}
 F_j(\alpha)=\sum_{p^j<N} e(\alpha p^j)\quad (1\le j\le4).
\end{equation}
Orthogonality gives
\begin{align}
 R_7(N)&=\av F_3^7\,e(-N\alpha),\label{cubegrid}\\
 R(N)&=\av F_1F_2F_3F_4\,e(-N\alpha).\label{mixedgrid}
\end{align}
Our choice of grid ensures that every frequency in either product has
absolute value $<Q$, so that only the zero frequency survives the
average. For fixed $D>0$ we take $U=L^D$ and define the major
and minor arcs by
\[
 \Maj=\bigcup_{q\le U}\ \bigcup_{\substack{a\bmod q\\(a,q)=1}}
 \{\alpha\in\T:\|\alpha-a/q\|\le U/N\},\quad
 \Min=\T\setminus\Maj.
\]

For $1\le j\le4$, define the corresponding real integrals by
\begin{equation}\label{density}
 v_j(\beta)=\int_2^{N^{1/j}}e(\beta t^j)\frac{\dd t}{\log t}
           =\int_{\R} g_j(u)e(\beta u)\dd u.
\end{equation}
Here $g_j(u)=u^{1/j-1}/\log u$ for $2^j\le u<N$ and
vanishes elsewhere, since $\dd t/\log t=u^{1/j-1}\dd u/\log u$ under
the substitution $u=t^j$. Splitting the first integral at
$|\beta|^{-1/j}$ and applying the first derivative test to the upper
part, we obtain
\begin{equation}\label{vbound}
                  |v_j(\beta)|\ll N^{1/j}(1+N|\beta|)^{-1/j}.
\end{equation}
For $\bk=(k_1,\ldots,k_r)$ equal to $\bk_7=(3,\ldots,3)$
with seven entries or $\bk_4=(1,2,3,4)$, put
\[
 \lambda=\lambda(\bk)=\sum_{i=1}^r\frac1{k_i},\quad
 G_{\bk}=g_{k_1}*\cdots*g_{k_r}.
\]

\begin{lemma}\label{lemme:grid}
For either vector $\bk$ and every $\gamma\in\R$,
\begin{equation}\label{gridcomplete}
 \frac1Q\sum_{\beta\in Q^{-1}\Z-\gamma}
        e(-N\beta)\prod_{i=1}^r v_{k_i}(\beta)
       =G_{\bk}(N).
\end{equation}
For $U\ge1$, the absolute sum over $N|\beta|>U$, including $1/Q$,
is $O(N^{\lambda-1}U^{1-\lambda})$, where $\lambda=\lambda(\bk)$.
\end{lemma}
\begin{proof}
The bound \eqref{vbound} gives absolute convergence and the tail
estimate since $\lambda>1$ and $N/Q\asymp1$. By Poisson summation
applied to $G_{\bk}(u)e(-\gamma u)$ with period $Q$, the left
side of \eqref{gridcomplete} is
$\sum_{b\in\Z}e(-bQ\gamma)G_{\bk}(N+bQ)$. The convolution is
continuous and supported on $[0,rN]\subset[0,Q)$, so only $b=0$
contributes.
\end{proof}

\subsection{Complete sums}
For $q=1$, we use a single reduced residue. Put $U_q=(\Z/q\Z)^\times$.
Uniformly on $\Maj$, for each fixed $K>0$ we have
\begin{equation}\label{SW1}
 F_j(a/q+\beta)=C_j(q,a)v_j(\beta)+O(N^{1/j}L^{-K}).
\end{equation}
Indeed, after discarding $p<N^{1/(2j)}$, the Siegel--Walfisz
theorem \cite{SW} and partial summation give \eqref{SW1} in the
range $q\le L^D$, $N|\beta|\le L^D$. Summation over the residue
classes and the total variation of the phase cost only powers of $L$.

For either $\bk$ write $W(q,a)=\prod_i C_{k_i}(q,a)$ and
\[
 T_W(q)=\starsum{a\bmod q}|W(q,a)|,\quad
 A_W(q;N)=\starsum{a\bmod q}W(q,a)e(-aN/q).
\]
There are $O(U^2)$ disjoint arcs for large $N$, each containing
$O(U)$ points of $\cG$. Thus the error in the major arc mean
from replacing the factors by their main terms in \eqref{SW1}
is $O(N^{\lambda-1}U^3L^{-K})$. On the arc about $a/q$ the values
of $\beta$ lie in $Q^{-1}\Z-a/q$. Applying Lemma \ref{lemme:grid}
at each centre and using $G_{\bk}(N)\ll N^{\lambda-1}$, we obtain
\begin{multline}\label{master}
 \av\one_{\Maj}e(-N\alpha)\prod_i F_{k_i}(\alpha)
 =G_{\bk}(N)\sum_{q\ge1}A_W(q;N)\\
 +O\bigg(N^{\lambda-1}
 \bigg\{U^3L^{-K}+U^{1-\lambda}\sum_{q\le U}T_W(q)
                   +\sum_{q>U}T_W(q)\bigg\}\bigg),
\end{multline}
provided $\sum_q T_W(q)$ converges. The bound on $G_{\bk}(N)$
follows from \eqref{vbound} and Fourier inversion.

For $(a,q)=1$ the Ramanujan sum gives
$C_1(q,a)=\mu(q)/\varphi(q)$. At a prime $p$ the identity
$\#\{x\in\F_p^\times:x^j=u\}=\sum_{\chi^j=1}\chi(u)$ for
$u\ne0$ reduces the remaining sums to Gauss sums. The classical
Gauss sum evaluation and the Chinese remainder theorem yield
\begin{equation}\label{squarefree}
       |C_j(q,a)|\ll_{\eps} q^{-1/2+\eps}
            \quad (j=2,3,4,\ q\text{ squarefree}).
\end{equation}

Let $(a,p)=1$. For $p\ne3$ and $j\ge2$, summing over the lifts
$x+tp^{j-1}$ of a unit modulo $p^{j-1}$ gives zero, since the
linear term in $t$ gives a nontrivial complete additive character sum.
For $p=3$ and $j\ge3$ we instead take $x+t3^{j-2}$ with $t\bmod9$.
The phase increment is then $ax^2t/3$ modulo one, and the sum again
vanishes. Together with \eqref{squarefree} this gives
\begin{equation}\label{eq:cubiccomplete}
 C_3(p^j,a)=0\quad(j\ge2,\ p^j\ne9),\quad
 |C_3(q,a)|\ll_{\eps}q^{-1/2+\eps}\quad ((a,q)=1).
\end{equation}

\subsection{The singular integral}\label{sec:singint}
Put $a_i=1/k_i$ and
\[
 \Delta_r=\{\bt:t_i>0,\ \textstyle\sum_i t_i=1\}.
\]
We take $t_r=1-\sum_{i<r}t_i$ and write
\[
 \dd\mu_{\bk}(\bt)=\prod_{i=1}^r t_i^{a_i-1}\dd t_1\cdots\dd t_{r-1}.
\]
Changing variables $u_i=Nt_i$ in the convolution gives
\begin{equation}\label{simplex}
 G_{\bk}(N)=N^{\lambda-1}
  \int_{\substack{\bt\in\Delta_r\\Nt_i\ge2^{k_i}\ (1\le i\le r)}}
       \prod_{i=1}^r\frac1{L+\log t_i}\dd\mu_{\bk}(\bt).
\end{equation}

\begin{lemma}\label{lem:real}
For either vector $\bk$, as $N\to\infty$, we have 
\begin{equation}\label{two}
 G_{\bk}(N)=\frac{\prod_i\Gamma(a_i)}{\Gamma(\lambda)}
 \frac{N^{\lambda-1}}{L^r}
 \bigl(1+O(1/L)\bigr).
\end{equation}
\end{lemma}
\begin{proof}
On $\min_i t_i\ge N^{-1/2}$, we have
\[
 \prod_i\frac{L}{L+\log t_i}
 =1+O\bigg(\frac{\sum_i|\log t_i|}{L}\bigg).
\]
Since $a_i>0$, each $|\log t_i|$ is integrable with respect to
$\mu_{\bk}$. The complementary region has $\mu_{\bk}$-measure
$O(N^{-\min_i a_i/2})$. On the part of this region where
$Nt_i\ge2^{k_i}$ for every $i$, the product above is $O(L^r)$.
Thus \eqref{simplex} and the Dirichlet integral give
\[
 \frac{L^r G_{\bk}(N)}{N^{\lambda-1}}
 =\int_{\Delta_r}\dd\mu_{\bk}+O(1/L)
 =\frac{\prod_i\Gamma(a_i)}{\Gamma(\lambda)}+O(1/L).
 \qedhere
\]
\end{proof}

\section{The minor arcs}\label{sec:minor}

We first estimate the two even powers together. We then separate
the minor arcs near rational points, where a pointwise estimate
suffices after averaging, from the set $\cE$ on which we combine
a fourth moment estimate, Theorem \ref{thm:sixth} and a bound
for large values.

\subsection{Mixed moments}
\begin{proposition}\label{prop:norm}
For an absolute constant $C$, we have 
\begin{equation}\label{normmom}
 \av|F_2|^4+\av\bigl(|F_2|^2|F_4|^4\bigr)+\av|F_2F_4|^{8/3}\ll N L^C .
\end{equation}
In particular $\|F_2F_4\|_{8/3,Q}\ll N^{3/8}L^C$. 
\end{proposition}
\begin{proof}
We use the standard divisor estimates, for fixed $k\in\N$, we have 
\begin{equation}\label{divisor}
 \sum_{n\le Y}\frac{\tau(n)^k}{n}\ll_k(\log(2Y))^{2^k},\quad
 \sum_{n\le Y}\tau(n)^k\ll_k Y(\log(2Y))^{2^k}.
\end{equation}
Both follow from $\tau(n)^k\le\tau_{2^k}(n)$ and the harmonic
sum bound, where $\tau_j$ is the $j$-fold divisor function.

Orthogonality is exact in both even moments, since the frequency
differences have absolute value less than $Q$. By unique factorisation
in $\Z[\rmi]$, we have
$r_2(n)=\#\{(x,y)\in\Z^2:x^2+y^2=n\}\le4\tau(n)$ for $n\ge1$.
Hence $\av|F_2|^4\le\sum_{n\le2N}r_2(n)^2\ll NL^C$.
To estimate the mixed even moment, put $V=N^{1/4}$ and
$G(\mathbf y)=y_1^4+y_2^4-y_3^4-y_4^4$. This moment is bounded
by the number of solutions of
\[
          x_1^2-x_2^2=G(\mathbf y),\quad 1\le x_i<V^2,\quad1\le y_i<V.
\]
When $G\ne0$, factoring the difference of squares leaves at most
$\tau(|G|)$ choices for $x_1,x_2$. To average this bound, we use
the inequality
\begin{equation}\label{smallDiv}
                      \tau(n)\le32\sum_{\substack{d\mid n\\d\le V}}\tau(d)^{10}
\end{equation}
for $V\ge2$ and $1\le n\le2V^4\le V^5$.
Indeed, at most five prime factors exceed $V$, counted with
multiplicity. We group the remaining factors by multiplying them
successively and starting a new group whenever the next product would
exceed $V$. Two consecutive groups have combined product greater than
$V$, so ten groups would contradict $n\le V^5$. Among the group
products choose $d$ with $\tau(d)$ maximal, taking $d=1$ if there
are no groups. Submultiplicativity now gives
$\tau(n)\le 2^5\tau(d)^{10}$, as required.

Let $\rho(d)$ count the zeros of $G$ modulo $d$. For a solution
modulo $p^a$ with a unit coordinate, we may choose its position
and fix the other three coordinates. As a unit has at most eight
fourth roots even when $p=2$, this accounts for at most
$32p^{3a}$ solutions. If every coordinate is divisible by $p$,
there are $p^{4(a-1)}$ choices for $1\le a\le3$ and
$p^{12}\rho(p^{a-4})$ for $a\ge4$. With $\rho(1)=1$, induction gives
\[
 \rho(p^a)\le32(a+1)p^{3a}\quad(a\ge1),\quad
 \rho(d)\le d^3\tau(d)^6.
\]
The second bound follows by multiplicativity. Since each residue tuple
for $d\le V$ occurs at most $(2V/d)^4$ times, \eqref{smallDiv} gives
\[
 \sum_{\substack{1\le y_i<V\\ G(\mathbf y)\ne0}}\tau(|G(\mathbf y)|)
 \ll V^4\sum_{d\le V}\frac{\tau(d)^{10}\rho(d)}{d^4}
 \ll V^4\sum_{d\le V}\frac{\tau(d)^{16}}d\ll V^4 L^C .
\]

It remains to count the quadruples with $G=0$. Fix $u=y_1,v=y_3$.
Equal values contribute $O(V^2)$ quadruples in all. Otherwise there
are at most $\tau(|u^4-v^4|)$ choices for $y_2,y_4$. Indeed, the
positive difference of the two roots divides $|u^4-v^4|$, and
$(y+a)^4-y^4$ is strictly increasing for each $a>0$. We use
\[
 \tau(|u^4-v^4|)\le\tau(|u-v|)\tau(u+v)\tau(u^2+v^2).
\]
For $0<u,v<V$, $u\ne v$, the multiplicities of $|u-v|$ and $u+v$
are at most $2V$. Thus, by \eqref{divisor},
\[
 \sum_{\substack{0<u,v<V\\u\ne v}}\!\!\tau(w)^3
 \le 2V\sum_{n\le2V}\tau(n)^3+\sum_{n\le2V^2}r_2(n)\tau(n)^3
 \ll V^2L^C,\quad w=|u-v|,\,u+v,\,u^2+v^2.
\]
Applying H\"older's inequality to the three divisor functions gives
$O(V^2 L^C)$ quadruples. For each of these there are at most $V^2$
choices for $x_1=x_2$. We then have the
remaining bound
\[
 \av|F_2F_4|^{8/3}
   \le(\av|F_2|^4)^{1/3}(\av|F_2|^2|F_4|^4)^{2/3}
\]
by the two even moments by interpolation.
\end{proof}

\subsection{Cubic Weyl sums}
Put $\Lambda(q,\beta)=q(1+N|\beta|)^{2/3}$.
Write
\[
 \cW=\bigcup_{(a,q)=1}\{a/q+\beta:\Lambda(q,\beta)\le P^{1/7}\},
\]
and put $\cE=\T\setminus\cW$. For fixed $D$ and large $N$ we have $\Maj\subset\cW$. The arcs
forming $\cW$ are disjoint, since their radii are at most
$N^{-1}P^{3/14}$ whereas distinct centres are at least $P^{-2/7}$ apart.

\begin{lemma}\label{lem:point}
Let $0<\xi<1/100$ and $\eps>0$. For an absolute constant $C_0$,
uniformly in reduced fractions $a/q$, we have
\begin{align}
 |F_3(a/q+\beta)|&\ll_\xi P^{13/14+\xi}
          +P L^{C_0}\Lambda(q,\beta)^{-1/2+\xi}
                \quad (\Lambda(q,\beta)\le P^{1/7}),                \label{pointmajor}\\
 \sup_{\alpha\in\cE}|F_3(\alpha)|&\ll_{\eps} P^{13/14+\eps}.    \label{pointminor}
\end{align}
\end{lemma}
\begin{proof}
By Kumchev \cite[Theorem 3, (1.12)]{K}, with $k=3$, $\rho(3)=1/14$,
if $q\le W^{12/7}$, $(a,q)=1$ and $|q\alpha-a|<W^{-12/7}$, then
\begin{equation}\label{kumchev}
 \bigg|\sum_{W<p\le2W} e(\alpha p^3)\bigg|\ll_\xi
 W^{13/14+\xi}+\frac{q^\xi W(\log(2W))^C}
       {q^{1/2}(1+W^3|\alpha-a/q|)^{1/2}} .
\end{equation}
We split $F_3$ into dyadic blocks. Discarding $O(P^{1/2})$
terms leaves blocks with $P^{1/2}\le W\le P$, with at most two terms
per block to account for at the endpoints. Writing $\beta=\alpha-a/q$,
we have
\[
 \frac{W}{q^{1/2}(1+W^3|\beta|)^{1/2}}
 \le\frac{W}{q^{1/2}(1+W^3|\beta|)^{1/3}}
 \le P\Lambda(q,\beta)^{-1/2}.
\]
On $\cW$ the same fraction $a/q$ serves for every $W$, since
$|q\beta|\le P^{-3+3/14}< W^{-12/7}$. Summing \eqref{kumchev} and
using $q^\xi\le\Lambda^\xi$ gives \eqref{pointmajor}.
On $\cE$ we choose a Dirichlet approximation for each $W$ separately,
subject to the conditions of \eqref{kumchev}. Then $\Lambda>P^{1/7}$,
so the second term is $\ll P^{13/14+12\xi/7}L^C$. Summing over
the blocks gives \eqref{pointminor} on choosing $\xi$ sufficiently
small in terms of $\eps$.
\end{proof}

Just outside the major arcs, the pointwise bound
weakens as we approach a rational centre. There are few grid points
near these centres, however, and this gives the following mean estimate.

\begin{lemma}\label{lem:prune}
For any $A>0$ and $D$ sufficiently large in terms of $A$, we have
\begin{equation}\label{intermediate}
 \av\one_{\cW\setminus\Maj}|F_3(\alpha)|^6\ll_A P^3L^{-A}.
\end{equation}
\end{lemma}
\begin{proof}
On $\cW\setminus\Maj$, either $q>U$ or $N|\beta|>U$, so that
$\Lambda>U^{2/3}$. For
$H<\Lambda\le2H$ the number of points of $\cG$ in the corresponding
arcs is
\[
 \ll\sum_{q\le2H}\varphi(q)
        \bigg(1+\frac QN(2H/q)^{3/2}\bigg)\ll H^2.
\]
We now apply \eqref{pointmajor} and sum over dyadic values of $H$
between $U^{2/3}/2$ and $P^{1/7}$. The left side of
\eqref{intermediate} is thus
\[
 \ll_\xi P^3\bigg(P^{-1/7+6\xi}
               +L^{6C_0}U^{-2/3+4\xi}\bigg).
\]
The result follows on taking $\xi=1/1000$ and then $D$ sufficiently large.
\end{proof}

\subsection{Mean value estimates}\label{sec:large}
Write $F=F_3$. Since $2N<Q$, orthogonality on the grid and
Hua's lemma \cite[Lemma 2.5]{Vau} give
\begin{equation}\label{eq:cubicfourth}
 \av |F|^4=\int_0^1|F(\alpha)|^4\dd\alpha
 \le\int_0^1|f_P(\alpha)|^4\dd\alpha\ll_\eps P^{2+\eps}.
\end{equation}
The inequality follows by dropping the primality conditions
in the count of solutions. At the other end of the range we use
the following consequence of the truncated restriction estimate.

\begin{lemma}\label{prop:large}
For $0<\kappa<1/8$ and every $\eps>0$ we have
\begin{equation}\label{eq:tail}
 \av\one_{\{|F|>P^{7/8+\kappa}\}}|F|^6
 \ll_{\kappa,\eps}P^{3+\eps}.
\end{equation}
\end{lemma}

\begin{proof}
Put $T=P^{7/8+\kappa}$ and $M=\lfloor P\rfloor$. Write
$F(\alpha)=\sum_{x\le M} b_x e(\alpha x^3)$ with $b_x$ the
indicator of the primes $x<P$, so $\|b\|_2\le M^{1/2}$.
We apply the truncated restriction estimate of Henriot--Hughes
\cite[Theorem 4.1 of the preprint]{HH} with $k=3$, $\tau=1/4$
and auxiliary exponent $\kappa/2$. Its threshold
$M^{3/8+\kappa/2}\|b\|_2$ is less than $T/6$ for large $P$.
Hence, for $u=6+\eps>6$,
\[
 \int_{|F|>T/6}|F|^u\dd\alpha
 \ll_{\kappa,\eps} M^{u/2-3}\|b\|_2^u\le P^{u-3}.
\]
Multiplication by $(6/T)^{u-6}$ gives an upper bound
$O_{\kappa,\eps}(P^{3+\eps})$ for the sixth moment on this set.

To pass to $\cG$, let $\Phi_n$ be the Fej\'er kernel with
$\widehat\Phi_n(h)=(1-|h|/n)_+$ and put $K=2\Phi_{2N}-\Phi_N$.
As $\widehat K(h)=1$ for $|h|\le N$, we have $F=K*F$.
Positivity of the Fej\'er kernels and $2N<Q$ give
$\|K\|_1\le3$ and $\av |K(\alpha-\beta)|\le3$ for every $\beta$.
The part of the convolution with $|F(\beta)|\le T/6$ has modulus
at most $T/2$. Thus on $|F(\alpha)|>T$ the remaining part has
modulus at least $|F(\alpha)|/2$. H\"older's inequality gives
\[
 \one_{\{|F(\alpha)|>T\}}|F(\alpha)|^6
 \ll\int_{\T}|K(\alpha-\beta)|\one_{\{|F(\beta)|>T/6\}}
                      |F(\beta)|^6\dd\beta .
\]
Averaging over $\alpha\in\cG$ now proves \eqref{eq:tail}.
\end{proof}

For intermediate values we use the full sixth moment.
Since $3N<Q$, all frequencies in $|F|^6$ have absolute value less
than $Q$. Orthogonality on the grid and Theorem \ref{thm:sixth}
with $a_x$ the indicator of primes $x<P$ give
\begin{equation}\label{subset}
 \av|F|^6=\int_0^1 |F|^6\dd\alpha\le J_6(P)\ll_\eps P^{3+\eps}.
\end{equation}
For $\Omega\subseteq\T$ put
\[
 \mathcal I_4(\Omega)=\av\one_\Omega|F_1F_2F_3F_4|,\quad
 \mathcal I_7(\Omega)=\av\one_\Omega|F|^7 .
\]
By orthogonality $\|F_1\|_{2,Q}\le N^{1/2}$, so
Proposition \ref{prop:norm} and H\"older's inequality give
\begin{align}
 \mathcal I_4(\Omega)
 &\le \|F_1\|_{2,Q}\|F_2F_4\|_{8/3,Q}
       \big(\av\one_\Omega|F_3|^8\big)^{1/8}\notag\\
 &\ll N^{7/8}L^C\big(\av\one_\Omega|F_3|^8\big)^{1/8}.
 \label{e:H4}
\end{align}

\begin{proposition}\label{prop:minor}
For every $\eps>0$, we have
\begin{equation}\label{e:both}
 \mathcal I_4(\cE)\ll_\eps N^{13/12-1/168+\eps},\quad
 \mathcal I_7(\cE)\ll_\eps P^{4-1/20+\eps}.
\end{equation}
For every $A>0$ and $D$ sufficiently large in terms of $A$, we have
\begin{equation}\label{eq:nearminor}
 \mathcal I_4(\cW\setminus\Maj)\ll_A N^{13/12}L^{-A},\quad
 \mathcal I_7(\cW\setminus\Maj)\ll_A P^4L^{-A}.
\end{equation}
\end{proposition}

\begin{proof}
Put
\[
 H=P^{13/20},\quad T=P^{7/8+\kappa},\quad 0<\kappa<1/56,\quad
 V=\sup_{\alpha\in\cE}|F(\alpha)|\ll_\eps P^{13/14+\eps},
\]
where the last bound is \eqref{pointminor}. For $s=7,8$ we
divide the $s$th moment on $\cE$ into three parts.

For $|F|\le H$, we use $|F|^s\le H^{s-4}|F|^4$ and
\eqref{eq:cubicfourth} to obtain
\begin{equation}\label{eq:low}
 \av\one_{\cE}\one_{\{|F|\le H\}}|F|^s
 \ll_\eps H^{s-4}P^{2+\eps}
 =\begin{cases}
 P^{79/20+\eps}&(s=7),\\
 P^{23/5+\eps}&(s=8).
 \end{cases}
\end{equation}

On $H<|F|\le T$ we apply Theorem \ref{thm:sixth} in the form \eqref{subset} to obtain
\begin{equation}\label{eq:middle}
 \begin{aligned}
 \av\one_{\cE}\one_{\{H<|F|\le T\}}|F|^s
 &\le T^{s-6}\av\one_{\cE}\one_{\{H<|F|\le T\}}|F|^6\\
 &\ll T^{s-6}P^{3+\eps}
 =\begin{cases}
 P^{31/8+\kappa+\eps}&(s=7),\\
 P^{19/4+2\kappa+\eps}&(s=8).
 \end{cases}
 \end{aligned}
\end{equation}

For $|F|>T$, Lemma \ref{prop:large} and the bound for $V$ yield
\begin{equation}\label{eq:high}
 \begin{aligned}
 \av\one_{\cE}\one_{\{|F|>T\}}|F|^s
 &\le V^{s-6}\av\one_{\{|F|>T\}}|F|^6\\
 &\ll_{\kappa,\eps}P^{3+(s-6)13/14+\eps}
 =\begin{cases}
 P^{4-1/14+\eps}&(s=7),\\
 P^{5-1/7+\eps}&(s=8).
 \end{cases}
 \end{aligned}
\end{equation}
The low range dominates for $s=7$, while the high range dominates
for $s=8$. With $\kappa<1/56$ and after absorbing the auxiliary
losses into $P^\eps$, adding \eqref{eq:low}--\eqref{eq:high} gives
\begin{equation}\label{eq:splitmom}
 \av\one_{\cE}|F|^7\ll_\eps P^{4-1/20+\eps},\quad
 \av\one_{\cE}|F|^8\ll_\eps P^{5-1/7+\eps}.
\end{equation}

Inserting the eighth moment in \eqref{e:H4} yields
\[
 \mathcal I_4(\cE)
 \ll_\eps N^{7/8}L^C P^{(5-1/7+\eps)/8}
 \ll_\eps N^{13/12-1/168+\eps}.
\]
The bound for $\mathcal I_7(\cE)$ is precisely the seventh
moment estimate in \eqref{eq:splitmom}. Finally, on
$\Omega=\cW\setminus\Maj$ use
\[
 \av\one_\Omega|F|^s\le P^{s-6}\av\one_\Omega|F|^6
 \quad (s=7,8).
\]
Lemma \ref{lem:prune} with a sufficiently large logarithmic saving,
together with \eqref{e:H4}, now gives \eqref{eq:nearminor}.
\end{proof}

In particular, the only result from Theorem \ref{thm:sixth} needed
in the minor arc argument is
\begin{equation}\label{eq:middleonly}
 \av\one_{\cE}\one_{\{H<|F|\le T\}}|F|^6
 \ll_\eps P^{3+\eps}.
\end{equation}
Applying this estimate on dyadic subranges and summing over them gives
\eqref{eq:middle}, so no stronger moment estimate is required here.

\section{Proof of Theorem \texorpdfstring{\ref{thm:cubes}}{1}}\label{sec:firstproof}

We begin with the local factors for \eqref{cubes}.
From \eqref{eq:cubiccomplete} we have
$T_{C_3^7}(q)\ll_{\eps}q^{-5/2+\eps}$, so the series
\eqref{Cj} converges absolutely and uniformly in $N$. Let $k_3=9$
and $k_p=p$ for $p\ne3$. Grouping the additive characters
modulo $k_p$ by conductor gives the product
\begin{equation}\label{cubeprod}
 \Ser^{(7)}(N)=\prod_p\frac{k_p}{\varphi(k_p)^7}
   \#\bigg\{\bu\in U_{k_p}^7:
                       \sum_{i=1}^7 u_i^3\equiv N\pmod{k_p}\bigg\}.
\end{equation}
For the factors at $2$ and $3$ to be positive we need $N$ odd and
$9\nmid N$, respectively. These conditions suffice, since the cubes
of units modulo nine are the two signs, whose sevenfold sums run
through exactly the nonzero classes. Modulo $7$ the
sums of seven signs give every class. At every other prime $p\ge5$,
the set $V_p$ of cubes of units has cardinality
$(p-1)/\gcd(3,p-1)$. The Cauchy--Davenport theorem \cite{Dav}
gives
\[
 |7V_p|\ge\min\{p,7(|V_p|-1)+1\}=p.
\]
As the factors at large primes are $1+O(p^{-5/2})$ uniformly in $N$,
it follows that $\Ser^{(7)}(N)\asymp1$ for odd $N$ with $9\nmid N$
and vanishes otherwise.

\begin{proof}[Proof of Theorem \ref{thm:cubes}]
The seventh moment in \eqref{eq:splitmom} uses
Theorem \ref{thm:sixth} on the intermediate range.
By Proposition \ref{prop:minor}, for every $A>0$ and
$D$ sufficiently large in terms of $A$,
\begin{equation}\label{cubemin}
 \begin{aligned}
 \av\one_{\Min}|F|^7
 &=\mathcal I_7(\cW\setminus\Maj)+\mathcal I_7(\cE)\\
 &\ll_{A,\eps}P^4 L^{-A}+P^{4-1/20+\eps}
 \ll_A P^4 L^{-A},
 \end{aligned}
\end{equation}
where $0<\eps<1/20$. On the major arcs in \eqref{cubegrid}
we apply \eqref{master} with $\bk=\bk_7$, $W=C_3^7$ and
$\lambda=7/3$, obtaining an error
\[
 \ll_\eps P^4\{U^3 L^{-K}+U^{-4/3}+U^{-3/2+\eps}\}.
\]
Choosing $D$ and then $K$ sufficiently large gives
\begin{equation}\label{countcub}
 R_7(N)=\Ser^{(7)}(N)G_{\bk_7}(N)+O_A(P^4L^{-A}).
\end{equation}
If two of the primes coincide, the corresponding two factors in
\eqref{cubegrid} are replaced by $F(2\alpha)$. There are $\binom72$
choices for the pair. Since multiplication
by $2$ permutes $\cG$, H\"older's inequality gives
\[
 0\le R_7(N)-R_7^*(N)
 \le21\av|F(2\alpha)F(\alpha)^5|
 \le21\av|F|^6 .
\]
By orthogonality, Cauchy--Schwarz and Hua's lemma
\cite[Lemma 2.5]{Vau} for the fourth and eighth moments,
\[
 \av |F|^6\le J_6(P)
 \le\bigg(\int_0^1|f_P|^4\dd\alpha
           \int_0^1|f_P|^8\dd\alpha\bigg)^{1/2}
 \ll_\eps P^{7/2+\eps}.
\]
This is $O_A(P^4 L^{-A})$, so \eqref{countcub} holds for $R_7^*$
as well. Thus \eqref{eq:middleonly} suffices even when the primes
are required to be distinct.

For $\bk=\bk_7$ we have $a_i=1/3$ for all $i$
and $\lambda=7/3$.
For $N\in\cN_7$, we have $\Ser^{(7)}(N)\gg1$. Hence \eqref{two} and
\eqref{countcub} with $A=8$ give \eqref{seven}. In particular,
$R_7^*(N)>0$ for large $N\in\cN_7$.
\end{proof}

\section{Proof of Theorem \texorpdfstring{\ref{thm:mixed}}{2}}\label{sec:secondproof}

We first evaluate the singular series for \eqref{mixed}.
Put $W=C_1 C_2 C_3 C_4$. Since $C_1(q,a)=\mu(q)/\varphi(q)$,
only squarefree $q$ contribute. By \eqref{squarefree},
\[
 T_W(q)\ll_\eps q^{-3/2+\eps}.
\]
The Chinese remainder theorem gives multiplicativity of $A_W(q;N)$
in $q$. Including the zero frequency at each prime $p$ and
using orthogonality gives
\[
 1+A_W(p;N)
 =\sum_{a\bmod p}e(-aN/p)\prod_{j=1}^4 C_j(p,a)
 =\Ser_p(N).
\]
The series therefore converges absolutely, with
\begin{equation}\label{mixedseries}
 \sum_{q\ge1}A_W(q;N)=\prod_p\Ser_p(N)=\Ser(N).
\end{equation}
For even $N$ we have $\Ser_2(N)=2$. At an odd prime $p$ we can
take $u_2=u_4=1$ and $u_3=\pm1$. The two resulting values of $u_1$
differ by $2$, so at least one is a unit. This proves positivity at
every prime and, since $\Ser_p(N)=1+O(p^{-3/2})$ uniformly
in $N$, gives $\Ser(N)\asymp1$.

\begin{proof}[Proof of Theorem \ref{thm:mixed}]
The eighth moment in \eqref{eq:splitmom}, obtained by applying
Theorem \ref{thm:sixth} in \eqref{eq:middle}, gives the mixed
estimate of Proposition \ref{prop:minor}. Thus for any $A>0$,
\begin{equation}\label{mixmin}
 \begin{aligned}
 \av\one_{\Min}|F_1F_2F_3F_4|
 &=\mathcal I_4(\cW\setminus\Maj)+\mathcal I_4(\cE)\\
 &\ll_{A,\eps} N^{13/12}L^{-A}+N^{13/12-1/168+\eps}
 \ll_A N^{13/12}L^{-A},
 \end{aligned}
\end{equation}
where $0<\eps<1/168$ and $D$ is sufficiently large in terms of $A$.
On $\Maj$ in \eqref{mixedgrid} apply \eqref{master} with
$\bk=\bk_4$, $W=C_1C_2C_3C_4$ and $\lambda=25/12$.
By \eqref{mixedseries} the main term is $\Ser(N)G_{\bk_4}(N)$,
and the error divided by $N^{13/12}$ is
\[
 \ll_\eps U^3 L^{-K}+U^{-13/12}+U^{-1/2+\eps}.
\]
Taking $\eps=1/8$, then $D$ sufficiently large in terms of $A$,
and finally $K>A+3D$, we obtain
\begin{equation}\label{countmix}
 R(N)=\Ser(N)G_{\bk_4}(N)+O_A(N^{13/12}L^{-A}).
\end{equation}

To pass to distinct primes, suppose first that $p_1=p_j$ with $j>1$
in \eqref{mixed}. The other two primes determine the common prime by
strict monotonicity, and there are at most $N^{5/6}$ choices for them.
If two of $p_2,p_3,p_4$ coincide, the common prime and the remaining
one determine $p_1$, again with at most $N^{5/6}$ choices. Hence
\begin{equation}\label{repmix}
 0\le R(N)-R^*(N)\ll N^{5/6}.
\end{equation}
This proves \eqref{countmix} for $R^*$ as well. For $\bk=\bk_4$
the gamma factor in \eqref{two} is $b$ as defined in \eqref{bc}.
Since $\Ser(N)\asymp1$ for even $N$, taking $A=5$ in \eqref{countmix}
gives \eqref{eq:mix}. In particular,
$R^*(N)>0$ for all sufficiently large even $N$.
\end{proof}

\section{Equal sums of three cubes}\label{sec:congruence}

The first inequality in \eqref{eq:sixth} follows by orthogonality.
For the second, fix $\eta>0$ and put $\gamma=3+\eta$. We shall
prove $J_6(P)\ll_\eta P^\gamma$. All constants in the proof may
depend on $\eta$. After dividing the six entries in
\eqref{eq:equalcubes} by their common divisor, move a largest entry
to the last position and put it in $(B/2,B]$. We allow each of
the other entries to range up to $B$. For $B\ge1$ put
\[
 G(\by)=y_1^3+y_2^3+y_3^3-y_4^3-y_5^3,\quad
 L_{\ba}(\by)=y_5+\sum_{i=1}^4a_iy_i.
\]
Let $\cA(B)$ consist of $\by\in[1,B]^5\cap\Z^5$ such that
\[
 G(\by)=z^3,\quad B/2<z\le B,\quad
 z\in\Z,\quad \gcd(y_1,\ldots,y_5,z)=1.
\]
Write $\cA_{\ba,q}=\{\by\in\cA(B):q\mid L_{\ba}(\by)\}$.

\begin{proposition}\label{classes}
There is an integer $D=D(\eta)\ge1$ with the following property.
For all sufficiently large $B$ and every prime
$B^\gamma\le q\le2B^\gamma$, all but $O_\eta(q^3)$ vectors
$\ba\in\F_q^4$ admit a nonzero form $R_{\ba}\in\Q[\by]$
of degree $D$ vanishing on $\cA_{\ba,q}$.
\end{proposition}

We first deduce Theorem \ref{thm:sixth} from this proposition.
The next lemma controls the number of primitive points on any
one of the hypersurfaces that occur. We prove the proposition
in Sections \ref{sec:input}--\ref{sec:finish}.

\begin{lemma}\label{proper}
For every nonzero form $R\in\Q[\by]$ of degree $1\le d\le D$,
\[
 \#\{\by\in\cA(B):R(\by)=0\}\ll_\eps D^{C_1}B^{3+\eps}
\]
with $C_1$ absolute, uniformly in the coefficients.
\end{lemma}

\begin{proof}
First impose
a nonzero homogeneous linear relation on the six variables of
$G(\by)=z^3$. If only one variable occurs there is no solution.
Otherwise split the variables into two triples, each with a nonzero
linear part. Matching the cubic and linear values of the two triples,
Cauchy's inequality reduces the estimate to
\[
 \#\{ \bu,\bv\in[1,B]^3\cap\Z^3:
 \textstyle\sum_{i=1}^3\sigma_i(u_i^3-v_i^3)=0,\
 \boldsymbol c\cdot(\bu-\bv)=0\}\ll_\eps B^{3+\eps}
\]
for $\sigma_i=\pm1$ and $\boldsymbol c\ne0$.
If some $u_i=v_i$, use the divisor bound for a fixed nonzero
difference of cubes in the other two pairs. This gives
$O_\eps(B^{3+\eps})$, including the diagonal.
Otherwise put $h_i=u_i-v_i$, $s_i=u_i+v_i$. There are $O(B^2)$
choices for $\boldsymbol h$ and
\[
 3\sum_i\sigma_i h_i s_i^2=-\sum_i\sigma_i h_i^3.
\]
Choose two coefficients of like sign and fix the third $s_i$.
We obtain $A s_1^2+C s_2^2=M$, say, where $1\le A,C\ll B$ and
$1\le M\ll B^3$ in the soluble case. In the maximal order of
$\Q(\sqrt{-AC})$, the element $As_1+s_2\sqrt{-AC}$ has norm $AM$.
There are at most $\tau(AM)$ ideals of this norm, each with at most
six generators. This proves the linear estimate.

The projection $Y=\{G(\by)=z^3\}\subset\PP^5\to\PP^4_{\by}$
is finite and surjective. Hence $Y\cap\{R=0\}$ is a divisor of
degree $3d$ on the smooth cubic fourfold $Y$. By Grothendieck--Lefschetz
\cite[Exp. XII, Cor. 3.7]{SGA}, the geometric Picard group of $Y$
is generated by $\mathcal O_Y(1)$. Each prime divisor over $\Q$ in this intersection thus has degree $3a$
for some $a\ge1$. For $a=1$ it is a rational hyperplane section,
since linear forms restrict surjectively to $H^0(Y,\mathcal O_Y(1))$.
For $a\ge2$ and a geometrically integral component, uniform dimension
growth \cite[Theorem 3, (35)]{BCN} gives $O(d^{C_2}B^3)$ rational
points of height at most $B$. If a prime divisor over $\Q$ splits
geometrically, its rational points lie on the intersections of
distinct conjugate components. These intersections have dimension
at most two and total degree $O(d^2)$ by B\'ezout. Their affine
cones therefore contain $O(d^2B^3)$ integral points in the box,
by successively slicing each positive-dimensional component
along a nonconstant coordinate and applying B\'ezout. There are at most
$3d$ components. Primitivity and positivity ensure that each
projective point contributes at most once.
\end{proof}

\begin{proof}[Deduction of Theorem \ref{thm:sixth} from Proposition \ref{classes}]
For large $B$, choose a prime $B^\gamma\le q\le 2B^\gamma$ by
Bertrand's postulate. With $D$ as in Proposition \ref{classes},
put $N=\#\cA(B)$ and $r=\binom{D+4}{4}$. Write $v_{\by}$ for the
vector of the $r$ monomials of degree $D$ evaluated at $\by$.
We may assume $N>B^{3+\eta/2}$, since otherwise $N\le q$.
Lemma \ref{proper} with $\eps=\eta/4$ shows that every hyperplane
through the origin contains fewer than $N/(2r)$ of the vectors
$v_{\by}$ for large $B$. Indeed, any set of rational vectors
contained in a real hyperplane lies in a rational hyperplane.

There is an invertible real matrix $A$ such that
\begin{equation}\label{eq:isotropic}
 w_{\by}=\frac{A v_{\by}}{\|A v_{\by}\|_2},\quad
 \sum_{\by\in\cA(B)}w_{\by}w_{\by}^{\mathsf T}=\frac Nr I_r.
\end{equation}
To see this, minimise $\sum_{\by}\log(v_{\by}^{\mathsf T}M v_{\by})$
over positive definite real symmetric $M$ of determinant one.
If the largest eigenvalue $\lambda$ tends to infinity, pass to a
subsequence on which a corresponding unit eigenvector tends to $e$.
For all but at most $N/(2r)$ vectors we have $e\cdot v_{\by}\ne0$.
For these the quadratic form is $\gg_B\lambda$, and for the others it
is at least $\lambda^{1-r}$, since the vectors are nonzero and integral.
The sum is at least $(N/2)\log\lambda+O_B(1)$. Thus a minimum exists.
At a minimiser take $A=M^{1/2}$ and vary $M$ as $A\exp(tH)A$ with
$H$ symmetric and $\tr H=0$. Differentiation at zero gives
$\sum_{\by}w_{\by}^{\mathsf T}H w_{\by}=0$. Taking traces now gives
\eqref{eq:isotropic}.

For uniform $\ba\in\F_q^4$, let $I_{\by}=\one_{\{\by\in\cA_{\ba,q}\}}$.
Then $\E I_{\by}=1/q$, and
$\operatorname{Cov}(I_{\by},I_{\by'})\le0$ for $\by\ne\by'$.
Indeed, the conditions are independent unless the two coefficient
rows are proportional. If they are proportional and consistent,
all $2\times2$ minors of the augmented rows vanish modulo $q$.
Since $q>2B^2$, they vanish over $\Z$. The two six-tuples are
then proportional by the cubic equation, and hence identical.

Set $S=(qr/N)\sum_{\by} I_{\by}w_{\by}w_{\by}^{\mathsf T}$.
By \eqref{eq:isotropic}, $\E S=I_r$. Thus
\begin{align*}
 \E\|S-I_r\|_{\rm F}^2
 &=\bigg(\frac{qr}{N}\bigg)^2
 \sum_{\by,\by'}\operatorname{Cov}(I_{\by},I_{\by'})
       (w_{\by}^{\mathsf T}w_{\by'})^2
 \le \frac{qr^2}{N}.
\end{align*}
If $R_{\ba}$ exists, the vectors occurring in $S$ lie in a proper
linear subspace. Hence $\|S-I_r\|_{\rm F}\ge1$. Proposition \ref{classes}
gives
\[
 1-O_\eta(q^{-1})\le\frac{qr^2}{N},\quad
 \#\cA(B)\ll_\eta q\ll_\eta B^\gamma.
\]
Enlarging the implied constant covers bounded $B$.
Divide by the common divisor $g$ and move a largest entry to the
last position, interchanging the two sides if necessary. Thus
\[
 J_6(P)\le6\sum_{g\le P}\sum_{1\le2^\nu\le P/g}
        \#\cA\bigg(\frac{P}{2^\nu g}\bigg)
 \ll_\eta P^\gamma\sum_{g\ge1}g^{-\gamma}
             \sum_{\nu\ge0}2^{-\nu\gamma}
 \ll_\eta P^{3+\eta}.\qedhere
\]
\end{proof}

\section{Integral points and interpolation}\label{sec:input}
\subsection{Integral points}
We now prove Proposition \ref{classes}. Our aim is to exploit a
single linear congruence shared by many solutions of the cubic
equation. With $\gamma=3+\eta$ as in Section \ref{sec:congruence},
put
\[
 m=5+\lceil16/\eta\rceil,\quad n=4+5m,\quad H=\log B.
\]
Lift the four coefficients to $\{1,\ldots,q\}$. Consider the tuples
\begin{equation}\label{family}
 x=(\ba,\by_1,\ldots,\by_m),\quad
 \by_j=t_j\by'_j,\quad \by'_j\in\cA_{\ba,q},\quad
 1\le t_j\le\log B,\quad t_j\in\Z.
\end{equation}
A sequence is generic if every nonzero rational polynomial is eventually
nonzero on it. If Proposition \ref{classes} fails, there is a generic
sequence of \eqref{family} with $B\to\infty$. Indeed, otherwise some
nonzero $E\in\Q[x]$ would vanish on all such tuples for all large $B$.
This follows by enumerating the polynomials and avoiding successive
finite products. A nonzero coefficient of $E$ in the $m$ blocks
vanishes at only $O_E(q^3)$ points of the coefficient grid. For every
other $\ba$, the specialisation is nonzero. Put $D=\max(1,\deg E)$.
If no form of degree $D$ vanished on $\cA_{\ba,q}$, no nonzero
polynomial of degree at most $D$ could vanish on
\[
 \{t\by':\by'\in\cA_{\ba,q},\ 1\le t\le D+1,\ t\in\Z\}.
\]
In fact interpolation in $t$ separates its homogeneous parts, which
can be raised to degree $D$ by multiplying by powers of $y_1$.
Apply this in each block to contradict the vanishing of $E$.

Fix such a sequence. For suitable integers $h_j,z_j,c_{ji}$ we have
\begin{equation}\label{relations}
 L_{\ba}(\by_j)=qh_j,\quad G(\by_j)=z_j^3,\quad
 \sum_{i=1}^5 c_{ji}y_{ji}=t_j.
\end{equation}
Indeed any common prime divisor of the five entries of $\by'_j$
divides its associated sixth entry. Iterated B\'ezout identities give
$|c_{ji}|\le B^{O(1)}$. Moreover, we have 
\begin{equation}\label{height}
 \log q=\gamma H+O(1),\quad B/2<z_j\le B\log B,\quad
 \|\by_j\|_\infty\le B\log B,\quad (q,\textstyle\prod_jz_j)=1.
\end{equation}

The key inequality is
\begin{equation}\label{margin}
 (m-1)\gamma+2m-(4\gamma+5m)
   =(m-5)\eta-15\ge1.
\end{equation}
The four coefficients and the $5m$ coordinates of the blocks
contribute $4\gamma+5m$ to the height bound. Divisibility by
powers of the common modulus $q$ saves $(m-1)\gamma$, and the
$m$ cubic equations give a further saving of $2m$ through
powers of $\prod_j z_j$. Thus we may take $\gamma$ arbitrarily
close to $3$ by increasing the number of blocks.

Fix $0<\delta<1/(2(5\gamma+6m))$. For all sufficiently large
integers $A$ we have
\begin{equation}\label{surplus}
 \begin{split}
 b_1&=\lfloor(m-1-\delta)A\rfloor,\quad
 b_2=\lfloor(2-\delta)A\rfloor,\\
 L&=(1+\delta)A(4\gamma+5m)<D_0=\gamma b_1+mb_2.
 \end{split}
\end{equation}
Indeed, by \eqref{margin} the difference $D_0-L$ is at least
$A\{1-\delta(5\gamma+6m)\}-(\gamma+m)>0$.

\subsection{Witt vectors}
From now on $P$ denotes a power of the auxiliary prime $p$.
It is independent of the length in \eqref{eq:sixth}.

Let $s\ge2$, $P=p^{s-1}$ and $\kappa=\overline{\F}_p$. We use the
length $s$ Witt ring $W_s(\kappa)$ \cite{Witt} with slots $X_0,\ldots,X_{s-1}$.
Its laws are obtained by making the polynomials
$\sum_{i=0}^j p^i X_i^{p^{j-i}}$ additive and multiplicative over
$\Z$, then reducing the resulting laws modulo $p$.
The integer map sends $\Z$ to $W_s(\F_p)=\Z/p^s\Z$.
For a scalar polynomial in the slots we use the two gradings
\[
 \wt(X_j)=p^j,\quad \en(X_j)=jp^j .
\]
Degree means maximum weight, unless ordinary degree is specified.
Energy means maximum $\en$. We write $[a]=(a,0,\ldots,0)$.
Multiplication by $[a]$ scales slot $j$ by $a^{p^j}$.

For Witt addition and independent increments $\Xi$, put
\[
 D_\alpha g(X)=[\Xi^\alpha]g(X+\Xi),\quad
 \ind_z g=\min\{\wt(\Xi^\alpha):D_\alpha g(z)\ne0\}
\]
with minimum $+\infty$ for the zero polynomial. Agreement through
weight $w$ at $z$ means that the difference has index $>w$.
A ring polynomial uses Witt addition and multiplication.
Substitution of ring polynomials of ordinary degree $\le a$, $a\ge1$,
multiplies a degree bound by at most $a$ and preserves an energy bound.
Indeed, slot $j$ of a sum has weight $p^j$, and slot $j$ of a product
has weight $p^j$ in each factor. For energy, addition uses slots only
up to $j$. In characteristic $p$, writing $V^i[x]$ for a vector supported
at slot $i$, we have
\[
 X=\sum_i V^i[X_i],\quad
 V^i[x]V^j[y]=V^{i+j}[x^{p^j}y^{p^i}],\quad V^s=0 .
\]
The identities follow from the ghost laws, or from
$V^i[x]=p^i[x^{1/p^i}]$ over the perfect field $\kappa$.
The right hand entry has energy $(i+j)p^{i+j}$, which proves
the assertion by distribution. In particular, the ideal of vectors
with zero base slot has $s$th power zero. If a ring polynomial $U$
vanishes at $z$, slot $j$ of $U(z+\Xi)$ has index at least $p^j$,
since each term of the ring expansion contains an increment.

\subsection{The matrix criterion}
We now state the form of the finite obstruction theorem
needed for our three matrices. The surplus in
\eqref{margin} will give the saving in \eqref{e:heights}.
The second ingredient is a polynomial matrix that identifies
the three alternatives at every centre and recovers the identity
at any one prescribed centre. At each place of $\Q$, we use the
maximum entry norm, with $|p|_p=p^{-1}$ at a prime $p$.

\begin{proposition}[Finite obstruction for integral matrices]\label{prop:obstruction}
Fix $s\ge2$, $T_0\in\N$, $C_*\ge1$, $\rho>0$ and $0<\zeta\le1$.
For all sufficiently large $k$, given $l\in\N$ and $A_0\ge1$, there
are $N\ge2$, $H_{\min}>0$ and $\Lambda>1$ for which the following
three requirements are incompatible.
\begin{enumerate}
\item The $N$ points $z_i\in\Z^l$ have $\|z_i\|_\infty\le e^{2H_i/k}$,
where $H_1\ge H_{\min}$ and $H_{i+1}\ge\Lambda H_i$.
\item For all large multiples $T$ of $T_0$, at each $z_i$ there are
three integral $r\times d$ matrices $S_{i,a}$, $a=0,1,2$, of rank
$d\ge1$, supported on disjoint row blocks. The dimensions are common
to the list, $r/d\le A_0$, and $r$ grows at most polynomially in $T$.
They satisfy
\begin{equation}\label{e:heights}
 \log\max_a\|S_{i,a}\|_\infty\le3TH_i,\quad
 \sum_v\min_a\log\|S_{i,a}\|_v\le-\zeta TH_i .
\end{equation}
\item For each such $T$, at arbitrarily large primes $p\equiv1\bmod4$,
every target $i_*$ admits a $d\times r$ polynomial matrix $\mathcal G$
over $\F_p$ on $l$ Witt vectors, of degree $\le C_*TP$, satisfying
\begin{equation}\label{e:jets}
 \begin{aligned}
  \mathcal G(S_{i,0}-S_{i,a})&\equiv0&&\quad\text{at }z_i
   \quad (1\le i\le N,\ 0\le a\le2),\\
  \mathcal G S_{i_*,0}&\equiv I_d&&\quad\text{at }z_{i_*}
 \end{aligned}
\end{equation}
through weight $\rho TP$, where $P=p^{s-1}$.
\end{enumerate}
\end{proposition}

Here the matrices in \eqref{e:jets} are reduced modulo $p$ and
the centres are mapped into $W_s(\F_p)$ by the integer map.

\begin{proof}
In \cite[Theorem 2.1]{OAabc} take $K=\Q(\sqrt{-1})$,
$b_0=3$ and $f=F=l$, and number the alternatives by $a+1$.
The integral matrices have the same ranks and row supports over
$K$. For each place $w$ of $K$ above a place $v$ of $\Q$,
the matrix norms at $w$ and $v$ agree. Since
$\sum_{w\mid v}[K_w:\Q_v]/[K:\Q]=1$, the weighted sum of local
minima in that theorem is exactly the sum in \eqref{e:heights}.
Every $p\equiv1\bmod4$ splits in $K$. At either place above $p$
the residue field is $\F_p$ and integers reduce in the usual way.
The jet conditions are therefore precisely \eqref{e:jets}.
\end{proof}

It remains to construct the matrices and their interpolating
polynomials from \eqref{relations}. The centres must be chosen
before the matrices, and the matrices before the auxiliary prime.

\section{The auxiliary polynomial}\label{sec:maps}
We work with $n$ independent Witt vectors $X=(\ba,Y_1,\ldots,Y_m)$,
where each $Y_j$ consists of five vectors. We write $Y=(Y_1,\ldots,Y_5)$ when treating a single block. All the substitutions in
this section are ring polynomials with integer coefficients.

\subsection{A cubic parametrisation}
Put
\[
 C=(u,1,0,u,1),\quad D'=(v+1,-u^2,w,v,0),\quad
 R=u(2v+1)+u^4 .
\]
Since $G(D'+bC)=G(D')+3bR$, we have
\begin{equation}\label{param}
 \psi(u,v,w,r,U)=r\{3R D'+(U-G(D'))C\},\quad
 G(\psi)=(3Rr)^3U.
\end{equation}
We record the inverse when $G(Y)=Z^3$. With $S=Y_1-Y_4$ and
$S,u,R$ units, take
\begin{equation}\label{inverse}
 u^2=\frac{Y_5-Y_2}{S},\quad v=\frac{Y_4-uY_5}{S},\quad
 w=\frac{Y_3}{S},\quad r=\frac{S}{3R},\quad t=\frac{Z}{S}.
\end{equation}
Then $Y=SD'+Y_5 C$, whence $Y=\psi(u,v,w,r,t^3)$ by
\eqref{param}. These identities hold over every ring where the
indicated divisions are possible.

The open set in \eqref{inverse} meets the generic point of $G(Y)=0$
in characteristic $p>3$, for both choices of $u$. Indeed, $G$ is
absolutely irreducible by projective smoothness, and
\[
 R=u\frac{Y_1+Y_4}{S}-\frac{2u^2Y_5}{S}+u^4 .
\]
To check nonvanishing, take $Y_1=1$, $Y_4=Y_5=0$, $Y_2=-a^2$, $Y_3^3=a^6-1$.
Then $R=\pm a+a^4$, nonzero for an indeterminate $a$.
Thus $R(u)R(-u)$ is nonzero at the generic point.

\subsection{Degree bounds}
Choose $0<\tau<\delta/(4(m+1))$. Use the following finite list of
maps from $n$ vectors to $n$ vectors.
\begin{enumerate}
\item Use the identity and the substitution
$Y_{j5}=U_j-\sum_{i\le4}a_iY_{ji}$, $1\le j\le m$.
Include its composition with $U_1=Q$, $U_j=Q R_j$ for $2\le j\le m$.
\item For each $j$ use $Y_j=\psi(u,v,w,r,U)$ and
$Y_j=\psi(u,v,w,r,t^3)$, leaving all other blocks and $\ba$ unchanged.
\end{enumerate}
In each case the source consists of independent coordinates.

\begin{lemma}\label{balance}
For $s$ sufficiently large, then $A$ sufficiently large, and every
sufficiently large prime $p$, put $D=AP$. There is a nonzero scalar
polynomial $g$ over $\F_p$ with
\[
 \deg g\le(n+\tau)D,\quad \deg_{X_i}g\le(1+\delta)D
 \quad(1\le i\le n).
\]
In each of the displayed coordinate systems, every monomial of the
pullback of $g$ has positive-slot weight in $[(1-\tau)D,(1+\tau)D]$
in each source vector.
\end{lemma}

\begin{proof}
Let $u=s-1$,
$H_u=\sum_{j=1}^u1/j$ and $\lambda=(nu+1)/H_u$.
Use all monomials of degree at most $(n+\tau)D$ and energy at
most $\lambda D$. For the positive slots alone write
\[
 a_{ij}=jp^j I_{ij}/D,\quad \sum_{i,j}a_{ij}\le\lambda,\quad
 Z_i=\sum_{j=1}^u a_{ij}/j ,
\]
where $I_{ij}$ are the exponents. Among the $N_+$ grid points of this
simplex the proportion with $\max_i|Z_i-1|>\tau/(4n)$ can be made
arbitrarily small, uniformly in $p$. Indeed under uniform volume
the barycentric second moments give
\[
 \mathbb E Z_i=1,\quad
 \operatorname{Var}Z_i=
 \frac{(nu+1)\sum_{j=1}^u j^{-2}-H_u^2}{(nu+2)H_u^2}
 \le 2/H_u^2 .
\]
Attach the positive rectangular mesh cell to each grid point.
The cells cover the simplex and lie in the simplex enlarged by
$nu^2/A$ in the sum constraint. For fixed $s$, the volume ratio tends
to one as $A\to\infty$ and the change of any $Z_i$ after rescaling is
at most $2nu^2/A$. Chebyshev's inequality gives the assertion.

Each typical grid point allows all base exponents up to $\tau D/(2n)$,
so the dimension is $\gg_{n,\tau}D^nN_+$. For every map in the list, require the coefficients of all monomials
whose positive slots are atypical to vanish. Each pullback has
degree $O_n(D)$ and energy $\le\lambda D$. Hence there are $O_n(D^n)$
conditions per atypical grid point, uniformly in $s,A,p$.
The list precedes $s$, so a nonzero solution exists by linear algebra.
For the identity, the lower bounds in the other $n-1$ vectors and
the total degree bound give
$\deg_{X_i}g\le(1+\tau+(n-1)\tau/(4n))D\le(1+\delta)D$.
\end{proof}

Fix $s,A$ as above, increasing $A$ so that \eqref{surplus} holds and
\[
 W=(2ns+1)P,\quad E=s+3,\quad EW\le\delta D/2 .
\]
In the linear change, before $U_1=Q$, $U_j=QR_j$, every monomial
has weight at least $(1-\tau)D$ in each $U_j$. After this substitution,
bihomogeneity gives weight at least $m(1-\tau)D$ in $Q$. At most
$(1+\tau)D$ comes from its positive slots. Thus
\begin{equation}\label{div1}
 Q_0^{b_1P+EW}\mid g(X)\big|_{L_{\ba}(Y_j)=QR_j,\ 1\le j\le m}.
\end{equation}
Here each $Y_{j5}$ is solved for. To free $R_1$, replace $Q$ by
$QR_1$ and $R_j$ by $R_j/R_1$ for $j\ge2$ on the open set
$R_{1,0}\ne0$. The only denominators are powers of $R_{1,0}$, so
the divisibility holds in the polynomial ring.

Likewise the change $U=t^3$ gives total weight at least $3(1-\tau)D$
in $t$, with at most $(1+\tau)D$ in its positive slots. Thus for
each $j$,
\begin{equation}\label{div2}
 t_0^{b_2P+EW}\mid g(X)\big|_{Y_j=\psi(u,v,w,r,t^3)}.
\end{equation}
Indeed, the two lower bounds for the base exponents are
$(m-1-(m+1)\tau)D$ and $(2-4\tau)D$, respectively.

\section{Divisibility estimates}\label{sec:jets}

We don't need to define the inverse in \eqref{inverse} at an integral
point. We use it only over the generic point of a divisor. In this
section, all base coordinates are scalar variables, and $\Xi$ consists
of $n$ independent Witt increments.

\subsection{Linear congruences}
Put $\Lambda_j=L_{\ba}(Y_j)-QR_j$. For
$\wt(\Xi^\alpha)\le2nsP$ there is a polynomial $B_{1,\alpha}$ of
degree $O(P)$ such that
\begin{equation}\label{linearjet}
 D_\alpha g(X)\equiv Q_0^{b_1P}B_{1,\alpha}(X,Q,\boldsymbol R)
\end{equation}
through weight $P$ at every centre with $\Lambda_j=0$ for all $j$.
To see this, eliminate the $Y_{j5}$ by $L_{\ba}(Y_j)=QR_j+\Lambda_j$.
Consider $g(X+\Xi)$ through combined weight $W$ in $\Lambda,\Xi$.
Scale all these increments by $[Q_0]^E$. Since $(Q-[Q_0])^s=0$,
the vector $[Q_0]^E$ is a multiple of $Q$. Hence, after the scaling,
each new value of the linear form is a multiple of $Q$ in the Witt
ring, even with the increments in $\ba$. By \eqref{div1} the scaled
expression is divisible by $Q_0^{b_1P+EW}$. A term of increment
weight $w$ has acquired the factor $Q_0^{Ew}$, so all remaining
coefficients are divisible by $Q_0^{b_1P}$. Extract $\Xi^\alpha$
and restore the $\Lambda_j$. Every discarded term has remaining
increment weight $>P$ and hence index $>P$ at the centres. This
proves \eqref{linearjet}. The degree assertion follows from the
fixed degrees of the substitutions.

\subsection{Cubic equations}
Let $Z_1,\ldots,Z_m$ be independent Witt vectors. Write
\[
 \Delta_j=G(Y_j)-Z_j^3,\quad
 \sigma=(1,1,1,-1,-1),\quad
 \mathcal Z_0=\prod_{j=1}^m Z_{j0}.
\]
For a choice $\boldsymbol i=(i_1,\ldots,i_m)\in\{1,\ldots,5\}^m$,
put $x_j=Y_{j i_j,0}$ and $\mathcal X=\prod_j x_j$.

\begin{lemma}\label{pivot}
There is an integer $M\ge1$, independent of $p$, such that for every
$\boldsymbol i$ and $\wt(\Xi^\alpha)\le2nsP$ we have
\begin{equation}\label{cubicjet}
 \mathcal X^{MP}D_\alpha g(X)
 \equiv \mathcal Z_0^{b_2P} B_{\boldsymbol i,\alpha}(X,\boldsymbol Z)
\end{equation}
through weight $P$ at every centre with $\Delta_j=0$ for all $j$.
Here $B_{\boldsymbol i,\alpha}$ is a polynomial of degree $O(P)$.
\end{lemma}

\begin{proof}
First eliminate the positive slots of the pivot vector $Y_{j i_j}$.
Take as free variables the slots of $\ba$, all the $Z_j$ and all the
nonpivot vectors. Over their polynomial ring adjoin the slots of
$\Delta,\Xi$ and the $x_j$, imposing the monic relations
\begin{equation}\label{monic}
 x_j^3=d_j+\sigma_{i_j}\Delta_{j0},\quad
 d_j=\sigma_{i_j}\Big(Z_{j0}^3-\sum_{h\ne i_j}\sigma_hY_{jh,0}^3\Big).
\end{equation}
The ring is free over the polynomial ring in the free variables and
the increments, with basis $\prod_jx_j^{e_j}$, $0\le e_j\le2$.

In slot $h>0$ of $G(Y_j)=Z_j^3+\Delta_j$, the new unknown occurs
linearly with coefficient $3\sigma_{i_j}x_j^{2p^h}$. Indeed, the
square of a vector supported in slot $h$ is zero through slot $h$,
and multiplication on that slot uses the $p^h$-th power of the
base coordinate. The formula for that slot thus has denominator
a power of $x_j$ of exponent $O_s(p^h)$ and numerator of weight
$O_s(p^h)$. For the induction, before earlier slots are replaced,
every monomial has weight $\le3p^h$. If the earlier bounds are
$C p^a$ in slot $a<h$, a common denominator $x_j^{3Cp^h}$ suffices
for their products, and division costs another $2p^h$ powers.
The numerator bound follows by the same weight count.

Since $\deg g\le(n+\tau)AP$, a fixed $M$ now clears every denominator
of $g(X+\Xi)$ after multiplication by $\mathcal X^{MP}$.
Reduce the resulting polynomial by \eqref{monic}, and discard
monomials of combined increment weight $>W$ in $\Delta,\Xi$.
The result has the unique expression
\begin{equation}\label{expand}
 \sum_{\boldsymbol e,\beta,\alpha}
 f_{\boldsymbol e,\beta,\alpha}
 x^{\boldsymbol e}\Delta^\beta\Xi^\alpha,\quad
 w=\wt(\Delta^\beta)+\wt(\Xi^\alpha)\le W,
\end{equation}
with scalar polynomial coefficients in the free variables.
All degrees are $O(P)$, since the base replacements have degree
at most three. Before truncation, restoring the actual defects
gives an identity of polynomials, first on $\mathcal X\ne0$ and then
everywhere by density.

Fix $j$ and put $\pi=Z_{j0}$. Localise the ring of free variables
at the prime $(\pi)$. Scale $\Delta,\Xi$ by $[\pi]^E$, also using
the scaled increments in \eqref{monic}. The new ring, truncated
at weight $W$, remains free over this local ring, with basis
$x^{\boldsymbol e}\Delta^\beta\Xi^\alpha$ as in \eqref{expand}.
Indeed the scaled ring is obtained by adjoining each $x_h$ with
$x_h^3=d_h+\sigma_{i_h}\pi^E\Delta_{h0}$ over the truncated
increment ring. The map fixes the basis powers of the $x_i$ and
multiplies each coefficient in \eqref{expand} by $\pi^{Ew}$.
All pivots are units, since each $d_i$ is a unit modulo $\pi$.
In particular the eliminated vectors can be recovered in this ring.

Write $Y'_j$ for the $j$th block after the scaled addition of $\Xi$.
The ring identities give
\[
 G(Y'_j)=Z_j^3+[\pi]^E B,\quad B\equiv0\pmod{(\Delta,\Xi)}
\]
where the last congruence is slotwise. Since $(Z_j-[\pi])^s=0$,
the binomial expansion of $[\pi]^E$ gives $[\pi]^E=Z_j^4 B_0$.
The increment ideal is nilpotent. As $p>3$, there is a Witt vector
$U$ reducing to $1$ modulo that ideal with
\[
 U^3=1+Z_j B_0B,\quad Z'_j=Z_j U,\quad G(Y'_j)=(Z'_j)^3 .
\]
Indeed the kernel of reduction on the Witt ring is nilpotent,
by nilpotence in the base slot and then in the ideal of zero base
slot. The root therefore lifts uniquely.

In every residue field modulo $\pi$ and the increments, the base
coordinates of the $j$th block give the generic
point of $G=0$, since its four nonpivot base coordinates are
indeterminates and $G$ is absolutely irreducible. In particular
$S$ and $(Y'_{j5}-Y'_{j2})/S$ are units, where
$S=Y'_{j1}-Y'_{j4}$. Adjoin a square root of the latter base
coordinate by a monic quadratic, a faithfully flat extension.
The root lifts to the Witt ring since $2$ and the root are units.
The computation following \eqref{inverse} shows that $R$ is a unit
on both branches. Thus \eqref{inverse} applies to $(Y'_j,Z'_j)$
with $t_0$ equal to $\pi$ times a unit.

By \eqref{div2} the scaled expression is divisible by
$\pi^{b_2P+EW}$. This descends by faithful flatness. Freeness in
\eqref{expand} implies
\[
 \pi^{b_2P+EW}\mid \pi^{Ew} f_{\boldsymbol e,\beta,\alpha},
 \quad \pi^{b_2P}\mid f_{\boldsymbol e,\beta,\alpha}.
\]
The coefficients were polynomials, so this holds before localisation.
The $Z_{j0}$ are distinct indeterminates. Taking their product,
extracting $\Xi^\alpha$ and restoring the defects proves
\eqref{cubicjet}, since the terms omitted after extraction have
index $>P$. No inverse is taken at an integral centre.
\end{proof}

We now remove the extra factors introduced by the choice of a pivot.
Use extra Witt variables $T_j,C_{ji}$ for $t_j,c_{ji}$ and write
\[
 R_j^*=\sum_{i=1}^5 C_{ji,0}Y_{ji,0},\quad
 e_0=5M+1,\quad \mathcal T=\prod_j T_{j0}^{e_0P}.
\]
At the centres satisfying \eqref{relations}, the scalar polynomial
$T_{j0}^P-(R_j^*)^P$ has index at least $P$. Thus through weight $P$
we have
\begin{equation}\label{bez}
 T_{j0}^{e_0P}\equiv (R_j^*)^{e_0P}
 +e_0(R_j^*)^{(e_0-1)P}\{T_{j0}^P-(R_j^*)^P\}.
\end{equation}
Every term on the right is in the ideal generated by the five
$Y_{ji,0}^{MP}$. In fact in expanding $(R_j^*)^{5M}$ some exponent
of a $Y_{ji,0}$ is at least $M$, and we then take the $P$-th power.
Multiply \eqref{bez} over $j$ and apply Lemma \ref{pivot} termwise.
Together with \eqref{linearjet}, this gives the simultaneous congruences
\begin{equation}\label{commonjets}
 \mathcal T D_\alpha g(X)
 \equiv Q_0^{b_1P} A_{1,\alpha}
 \equiv \mathcal Z_0^{b_2P} A_{2,\alpha}
\end{equation}
through weight $P$, with polynomial quotients of degree and energy
$O(P)$. Here $Q,R_j,Z_j$ represent $q,h_j,z_j$, respectively.
The factor $\mathcal T$ uses only the small multipliers $t_j$.

\section{Interpolation matrices and the proof of
Proposition \texorpdfstring{\ref{classes}}{6.1}}\label{sec:finish}

We turn \eqref{commonjets} into the three matrices of
Proposition \ref{prop:obstruction} at each centre. The first
matrix controls the norm at infinity. The other two exploit,
respectively, the primes dividing $q$ and those dividing
$\prod_j z_j$. The two sets of primes are disjoint by
\eqref{height}.

\subsection{Choice of centres}
We first arrange that the integral centres can be chosen before
the prime $p$. Write $z_0$ for the base slots.
\begin{lemma}\label{projection}
Let $g\ne0$ have degree $\le aP$ in $n$ Witt vectors, with $n,s,a$ fixed.
For sufficiently large $p$, there is a polynomial in the base slots satisfying
\[
 R_p\ne0,\quad\deg_{\rm ord}R_p\ll_{n,s,a}1,\quad
 R_p(z_0)\ne0\ \Longrightarrow\ \ind_z g\le2nsP.
\]
\end{lemma}
\begin{proof}
We argue by induction on $s$, the assertion being immediate for $s=1$.
An invariant derivative of weight $w$ lowers the index by at most $w$,
by extracting the increment coefficient in $g(z+(\Xi+\Xi'))$.
This uses homogeneity of addition in the increment weights.

Eliminate a last slot $Y$ of ordinary degree $b$ from the current
polynomial $g$. Let $\partial$ extract the linear increment in the
preceding slot of that vector. This invariant derivation satisfies
$\partial^p=\partial_Y$. On the subgroup supported in the last two slots
$(x,Y)$ the length-two addition law gives
$\partial=\partial_x-x^{p-1}\partial_Y$.
Its $p$th iterate sends $Y$ to $-(p-1)!=1$ and kills the other
coordinates. Both derivations are invariant, so equality at the origin suffices.

Over the field of the other slots the polynomials
$g,\partial g,\ldots,\partial^b g$ are independent for $p>b$.
Otherwise, the span up to the first dependence would be stable under
$\partial$, hence would contain all $\partial_Y^i g$ for $0\le i\le b$,
of distinct degrees. Here $\partial$ preserves the coefficient field
and does not increase $Y$-degree by triangularity.
Their coefficient determinant in $1,Y,\ldots,Y^b$ is nonzero.
Adding the higher columns times the corresponding powers of $Y$ to
the first column expresses it as a polynomial combination of the rows'
values. Its index is at least $\ind_z g-bP/p$. Its degree is bounded
by $(b+1)\deg g$. Thus an upper bound $aP$ changes to $a(a+1)P$.
Eliminating all $n$ last slots costs at most $P$ in index for large $p$.

Write the resulting nonzero polynomial in the shorter vectors $U$ as
\[
 g_1(U)=\sum_{0\le I_{ij}<p}U^I g_I(U)^p,\quad
 \deg g_I\ll_{n,s,a} P/p .
\]
Modulo the individual $p$th powers of the increment slots, the monomials
$(U+\Xi)^I$ form a basis over $\kappa[U]$. Indeed, the differences
$(U+\Xi)_{ij}-U_{ij}$ give a triangular change with diagonal one,
preserving this ideal in both directions. Adding back the $U_{ij}$
gives an invertible triangular change of basis. Since
$g_I(U+\Xi)^p=g_I(U)^p$ in this quotient, comparing coefficients
expresses $g_I^p$ as a polynomial combination
of derivatives of $g_1$ of weights at most
$n\sum_{j=0}^{s-2}(p-1)p^j=n(P-1)$. Choose a nonzero $g_I$.
Off the hypersurface given by induction for $g_I$ we get
\[
 \ind_z g\le P+n(P-1)+p\ind_{z_{<s-1}}g_I
 \le P+n(P-1)+2n(s-1)P\le2nsP.\qedhere
\]
\end{proof}

Apply Lemma \ref{projection} to the polynomials $g=g_p$ of
Lemma \ref{balance}, restricting to primes $p\equiv1\bmod4$.
There are a nonzero $R\in\Q[X]$ and an infinite set $\mathcal P$
of such primes for which every fixed $x\in\Z^n$ satisfies
\[
 R(x)\ne0\ \Longrightarrow\ R_p(\bar x)\ne0
       \quad(p\in\mathcal P,\ p\text{ sufficiently large}).
\]
Indeed, evaluate all monomials up to the common degree bound.
Choose a longest independent list of evaluation vectors at integral
points which are simultaneous zeros of $R_p$ for infinitely many $p$.
Restrict to these primes. The vectors cannot span, by reduction of a
nonzero determinant. Take $R$ from a rational linear form annihilating
their span. Maximality gives the implication, and genericity excludes
only finitely many $x$ in our sequence.

We next express the coordinates of the chosen points in terms
of their digits.
For a large fixed integer $k$ take $\theta=\lceil e^{H/k}\rceil$.
For each of the integers
\[
 \ba,\quad y_{ji},\quad q,\quad z_j,\quad h_j,\quad c_{ji},\quad t_j
\]
use $n_u=\lfloor k w_u\rfloor+2$ signed digits to base $\theta$,
padding with zeros so that the number of digits for each coordinate
is the same at every centre. Here
$\log\max(1,|u|)\le(w_u+o(1))H$.
Take $w_{a_i}=w_q=\gamma$, $w_{y_{ji}}=w_{z_j}=1$, $w_{t_j}=0$
and any fixed sufficiently large bounds for $h_j,c_{ji}$.
This works for all large $H$ by \eqref{height}.
Henceforth $z\in\Z^l$ denotes the list consisting
of $\theta$ and the digits. In particular $\|z\|_\infty\le\theta$.

Write $u(Z)$ for the digit polynomial with the base also a variable.
It has ordinary degree $\le n_u$. We use Witt evaluation in the $l$
vectors $Z$ and ordinary evaluation at $V=Z_0^P$ componentwise,
so $u(Z)_0^P=u(V)$. Set
\[
 g_1=q,\quad g_2=\prod_j z_j
\]
as digit polynomials. Their values at every centre are coprime.
Choose any finite list from the tail of the sequence, and fix one
target. For all sufficiently large $p\in\mathcal P$, Lemma \ref{projection}
gives $\wt(\Xi^\alpha)\le2nsP$ with $D_\alpha g$ nonzero at the
integer Witt image of $x$ at the target. Define
\[
 F_0(Z)=\prod_j t_j(V)^{e_0}\cdot (D_\alpha g)(x(Z)),\quad
 F_\nu(Z)=g_\nu(V)^{b_\nu}A_\nu(Z)\quad(\nu=1,2),
\]
where $A_\nu$ results from digit substitution in \eqref{commonjets}.
These polynomials agree through weight $P$ at every centre.
Indeed, for any ring polynomial $U$, slot $h$ of the Witt
difference $U(\widetilde z+\Xi)-U(\widetilde z)$ has increment
weight at least $p^h$, where $\widetilde z$ denotes the Witt image
of $z$. At the target $F_0$ is nonzero for large $p$, since each
$t_j$ is a fixed positive integer.

For a fixed integer $C>D_0+2$, sufficiently large independently of
$k,p$, we have
\begin{equation}\label{sizes}
 \deg F_0\le(kL+O(1))P,\quad
 \deg F_a\le CkP,\quad \en F_a\le CP\quad(0\le a\le2).
\end{equation}
In fact, the first degree is bounded by
$(1+\delta)AP\sum_{u\text{ in }x}n_u+2me_0 P$.
The derivative does not increase any vector degree.
The remaining bounds follow since digit substitution multiplies degree
by $O(k)$ and preserves energy, and base powers have zero energy.
Increase $C$ to ensure $\deg_{\rm ord} g_\nu^{b_\nu}\le(C-1)k$.

\subsection{Matrix construction}\label{sec:poly-matrices}
Choose rational $L_0$ and $\rho$ with $0<\rho<1/4$ and
\[
 L<L_0<(1-4\rho)D_0 .
\]
Take $T_0$ clearing the denominators of $\rho,L_0$.
For large multiples $T$ of $T_0$, put $J=\rho T$, $L_\nu^*=C$,
$L_0^*=L_0$, and in ordinary variables $w$ put
\[
 q_0=1,\quad q_\nu(w)=g_\nu(w)^{b_\nu(T-3J)},\quad
 N_a=kL_a^*T+J-\deg q_a .
\]
Index the three alternatives by $a=0,1,2$.
For each digit vector $z$, take one matrix $S_{z,a}$ per alternative,
supported on its own row block, with entries
\[
 S_{z,a}[(a,I),K]=[u^K]\big(q_a(z+u)(z+u)^I\big),
 \quad |I|\le N_a,\quad |K|\le J .
\]
Since $N_a\ge J$, the rows with $|I|\le J$ suffice for full
column rank. Indeed, the monomials $(z+u)^I$ with $|I|\le J$
form a basis modulo $(u)^{J+1}$, and multiplication by
$q_a(z+u)$ is invertible there since $q_a(z)\ne0$. Thus
\[
 \rank S_{z,a}=d=\binom{l+J}{l},\quad
 r=\sum_a\binom{l+N_a}{l},\quad r/d\le A_0(k).
\]
Here $r$ is the number of rows. For the maximum entry norm,
$H'=(C+1)H$ and large $k$, we have
\[
 \log\|S_{z,a}\|_\infty
 \le (kL_a^*T+J)\log(1+\theta)+O_k(T)
 \le (L_a^*+ \rho/k+o(1))TH .
\]
The sum of the absolute coefficients of $q_\nu$ contributes $O_k(T)$ to the logarithmic bound,
uniformly in $T$. Each entry in block $\nu$ is divisible by
$g_\nu(z)^{b_\nu(T-4J)}$, since extraction can affect at most $J$
factors. Using block zero at infinity and the separate blocks at the
primes of the coprime $g_1(z),g_2(z)$, we obtain
\[
 \sum_v\min_a\log\|S_{z,a}\|_v
 \le \big(L_0+\rho/k-(1-4\rho)D_0+o(1)\big)TH\le-\zeta TH'
\]
with $\zeta=((1-4\rho)D_0-L_0)/(2(C+1))$ for all large $k$ and
then large $H$. The remaining bounds follow from
$\|z\|_\infty\le\exp(2H'/k)$ and $L_a^*\le C$.

\subsection{Interpolation at the target}
The matrices are independent of the target and of $p$. We now
construct the polynomial matrix in \eqref{e:jets} for a prescribed
target. Take $p\in\mathcal P$ sufficiently large that reduction
preserves the degrees of the $q_a$. Put
\[
 \Phi_0=F_0^T,\quad
 \Phi_\nu=\sum_{j=0}^{J}\binom Tj F_\nu^{T-j}(F_0-F_\nu)^j .
\]
Since $F_0-F_\nu$ has index greater than $P$ at each centre,
the omitted terms of the binomial expansion have index greater
than $JP$. Hence the $\Phi_a$ agree through weight $JP$ at all
centres and are nonzero at the target.
By \eqref{sizes} their degrees are $\le kL_a^*TP$ for large $k$,
their energies are $\le CTP$, and
$g_\nu(V)^{b_\nu(T-J)}\mid\Phi_\nu$.
Factor out this last power and divide the remaining base exponents
by $P$ with remainder. Restoring the factor yields terms $m(Z)Q(V)$ with
\[
 \deg m\le CTP+l(P-1)\le(C+1)TP,\quad
 \deg Q\le kL_a^*T
\]
for $T\ge l$. In block $\nu$, each $Q$ carries the full indicated power.
Here positive slots contribute at most their energy to $\deg m$.

At each centre, use independent increments $Z=\widetilde z+\Xi$ in
the Witt ring and $w=\bar z+u$ in ordinary coordinates, truncating at
weight $JP$ in $\Xi$ and degree $J$ in $u$. Since $V-w=\Xi_0^P-u$,
in this quotient we have
\[
 Q(V)=\sum_{|I|\le 2J}([v^I]Q(w+v))(V-w)^I .
\]
In block $\nu$, at most $2J$ copies of $g_\nu^{b_\nu}$ are affected.
Of the $T-J$ copies, at least $T-3J$ remain, giving $q_\nu(w)$.
Since $\deg_w[v^I]Q(w+v)\le\deg Q-|I|$, in the quotient we obtain
\[
 \Phi_a(Z)=q_a(w)\Psi_a(Z,w),\quad
 \deg_w\Psi_a\le N_a-J,\quad
 \deg_Z\Psi_a\le(C+1+2\rho)TP .
\]
Here $\Psi_a$ is a single polynomial for all centres. It is obtained
by dividing the indicated Taylor coefficients in the polynomial ring
by $q_a(w)$ before evaluation.
At the target $z_*$, invert the common jet of the $\Phi_a$ and translate
back by Witt subtraction. The resulting polynomial $U(Z)$ has degree
at most $JP$, since translation by a constant does not increase degree.
For $|K|\le J$, define
\[
 \mathcal G[K,(a,I)]=[w^I]\,U(Z)(w-\bar z_*)^K\Psi_a(Z,w).
\]
The ordinary degrees are at most $N_a$. Multiplying by the matrix
of Taylor coefficients recovers the expansion at $\bar z$ through
degree $J$. On the Witt jet at $z$, we obtain
\[
 (\mathcal G S_{z,a})_{K,K'}=[u^{K'}]\,U(Z)
              (\bar z+u-\bar z_*)^K\Phi_a(Z).
\]
This is independent of $a$ and equals $\mathbf 1_{\{K=K'\}}$ at $z_*$.
The coefficients of a suitable $\mathcal G$ can be taken in $\F_p$ by linear
algebra, since the conditions are linear over $\F_p$.
The degree bound is 
$$(C+1+3\rho)TP\le(C+3)TP.$$

\begin{proof}[Completion of the proof of Theorem \ref{thm:sixth}]
It remains to rule out the generic sequence constructed in
Section \ref{sec:input} under the assumption that
Proposition \ref{classes} fails. We recall the order of choices.
The constants $s,T_0,\rho,\zeta$ and the constant $C$ in
\eqref{sizes} are independent of $k$. In
Proposition \ref{prop:obstruction} take $C_*=C+3$.
Choose $k$ sufficiently large
and then fix the digit length $l$ and the bound $A_0(k)$.
With $N,H_{\min},\Lambda$ supplied by the proposition, choose
$N$ points from the tail of the sequence, avoiding $R=0$, with
\[
 H_i=(C+1)\log B_i,\quad H_1\ge H_{\min},\quad
 H_{i+1}\ge\Lambda H_i .
\]
The digit bound gives $\|z_i\|_\infty\le e^{2H_i/k}$. For every
sufficiently large multiple $T$ of $T_0$, the three matrices
at each centre have full column rank and disjoint row supports.
Section \ref{sec:poly-matrices} gives $r/d\le A_0(k)$,
$r\ll_k T^l$ and the two estimates in \eqref{e:heights}.
Fix such a $T$. For each target, the construction of
Section \ref{sec:finish} gives \eqref{e:jets} for all sufficiently
large $p\in\mathcal P$. Since there are only $N$ targets, the same
primes work for all of them. This contradicts
Proposition \ref{prop:obstruction} and proves Proposition \ref{classes}.

Returning to the original length $P$, the second moment argument
of Section \ref{sec:congruence} gives $J_6(P)\ll_\eta P^{3+\eta}$.
Taking $\eta=\eps$ and applying orthogonality gives \eqref{eq:sixth}.
\end{proof}

\section*{Acknowledgements}
The authors would like to thank Professor Jianya Liu for many helpful discussions, valuable suggestions, and generous assistance throughout the preparation of this paper. We used GPT 6.3 to assist with our research and the preparation of this manuscript. The authors are supported by the National Key
Research and Development Program of China (No. 2021YFA1000700), the
National Natural Science Foundation of China (Nos. 12631001 \& 123B2001),
and the Key R\&D Program of Shandong Province, China (No. 2026ZLYS01).

\end{document}